\documentclass[12pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=5.5in,textheight=8.15in,headheight=16pt,centering]{geometry}
\usepackage{amsmath,amsthm,amssymb,mathtools,booktabs,microtype,xcolor}
\definecolor{ink}{RGB}{16,67,88}
\usepackage[colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,pdfauthor={David Ganz},pdftitle={Universal escape profiles in conservative polynomial flows with only periodic motion},pdfsubject={Lyapunov stability, periodic orbits and computability}]{hyperref}
\numberwithin{equation}{section}
\newtheorem{main}{Theorem}

\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\Sph}{\mathbb S}
\newcommand{\eps}{\varepsilon}
\newcommand{\ii}{\mathrm i}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:#1}}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\sech}{sech}
\DeclareMathOperator{\Div}{div}
\DeclareMathOperator{\im}{Im}
\DeclareMathOperator{\tr}{tr}
\title{Universal escape profiles in conservative polynomial flows with only periodic motion}
\author{David Ganz}
\date{}
\begin{document}
\maketitle

\begin{abstract}
How far can orbits from arbitrarily small neighborhoods of an equilibrium travel? We characterize the possible answers along computable arcs of equilibria of rational polynomial fields. The normalized escape function can be any function into the unit interval whose hypograph is effectively closed relative to the halting problem. One fixed homogeneous integer field realizes every such function on rationally parametrized arcs of unit equilibria. It preserves Euclidean norm and volume, and every nonstationary orbit is periodic.

The construction uses a periodically driven Euler top to detect simultaneous integer frequency ratios. A signed change of time closes the orbits while retaining all finite excursions relevant to stability. Stability at rational unit equilibria is complete at the third universal level of the arithmetical hierarchy. Existence on an input arc is complete for the lightface analytic sets. On one arc, equidistance on the stable points alone interprets full second-order arithmetic. We also realize the exact profiles with ambient perturbations for one norm-preserving homogeneous quadratic field. A separate quadratic construction preserves volume and gives the profiles relative to an invariant sphere.
\end{abstract}

\section{The question and the results}\label{intro}

Fix an equilibrium $p$. Start a solution arbitrarily close to $p$, wait as long as necessary, and record the largest distance from $p$ that can still be attained in the limit of shrinking initial neighborhoods. At a Lyapunov stable point the answer is zero. Even for periodic motion a point can have a positive answer. A periodic orbit returns to its starting point, but its diameter need not tend to zero as the starting point approaches an equilibrium.

Here we determine the full range of this dependence on the equilibrium. In particular, the polynomial coefficients, dimension and degree can all be fixed once. Only the location of the arc on which the question is asked has to change. Throughout, periodicity is a statement about each individual orbit. No common period or locally uniform period bound is assumed.

\subsection{Escape functions}

Write $\Phi_t(z)$ for the solution of an autonomous ordinary differential equation with initial value $z$, and write $T(z)$ for the right endpoint of its maximal interval. Let $E:[0,1]\to\R^m$ be an arc of equilibria. For $x\in[0,1]$ define
\begin{equation}\label{profile}
 H_E(x)=\inf_{\eps>0}\ 
 \sup_{\substack{\|z-E(x)\|<\eps\\0\le t<T(z)}}
       \min\{1,\|\Phi_t(z)-E(x)\|\}.
\end{equation}
Unless a restriction is specified, the initial states range over the whole Euclidean space. For a field preserving the unit sphere and an arc on that sphere, one can also take only starts on the sphere. Distances there are chord distances. We call \eqref{profile} the escape profile of the arc. The truncation gives a common codomain even for fields with unbounded solutions.

For polynomial fields bounded solutions extend through finite endpoints. Thus $H_E(x)=0$ means precisely that for every $\eps>0$ all sufficiently near starts are forward complete and stay within distance $\eps$ of $E(x)$. In statements about an invariant submanifold the same definition is used with the indicated restrictions on starts.

Write $K$ for the halting problem. A subset of a box is \emph{effectively open relative to $K$} if it is the union in that box of rational open rectangles enumerable with oracle $K$. A function $H:[0,1]\to[0,1]$ will be called \emph{admissible} if
\begin{equation}\label{strict}
             \{(x,y)\in[0,1]^2:y>H(x)\}
\end{equation}
is effectively open relative to $K$. A code for such a function is an index for an enumeration of \eqref{strict}. All our uniform assertions on such codes are conditional only on the code being valid. Deciding validity is unnecessary.

\begin{main}[Periodic realization]\label{mainA}
Every escape profile of a computable arc of equilibria of a rational polynomial field is admissible. Conversely, in a fixed dimension there is one homogeneous polynomial field $F$ over $\Z$ with
\[
            z\cdot F(z)=0,\qquad \Div F=0
\]
and a computable sequence of rationally parametrized arcs of unit equilibria realizing all admissible profiles. The realization is uniform from a code. It gives the same values for ambient perturbations and for perturbations on the sphere, even if the truncation is removed.

Every nonstationary orbit of $F$ is periodic. For each prescribed finite order the construction can make the field and all its derivatives through that order vanish on every test arc.
\end{main}

Here rational parametrization means a tuple of rational functions over $\Q$ with no poles on $[0,1]$. We exhibit the arcs explicitly. In fact all vary only one pair of coordinates along congruent circular arcs. Their locations are distinguished by another frozen pair. In particular the input arcs can be specified by a single rational number.

The two displayed identities imply completeness, conservation of Euclidean volume and conservation of surface measure on every centered sphere. The origin is stable for a direct reason. Its distance from every moving point is constant. All the decision problems below concern \emph{nonzero} equilibria.

\subsection{Consequences for decision problems}

Use computable many-one reductions on integer encodings, with the computability conventions of Soare~\cite{Soare}. The pointclasses $\Pi^0_3$ and $\Sigma^1_1$ have their ordinary lightface meanings. The former allows a prefix $\forall n\,\exists m\,\forall k$ over a recursive relation. The latter allows an initial existential quantifier over a function $\N\to\N$ followed by an arithmetical condition. We use $\N=\{0,1,\ldots\}$.

\begin{main}[Stability and its geometry]\label{mainB}
For the single field in Theorem~\ref{mainA} the following assertions hold.
\begin{enumerate}
\item The sets of stable parameters obtainable on the test arcs are exactly the countable intersections of uniformly $K$-effectively open sets.
\item Stability at an input rational unit equilibrium is $\Pi^0_3$-complete. Whether an input arc in the sequence contains any stable point is $\Sigma^1_1$-complete.
\item There is a rational stable point at which every choice of stability radii for the precisions $2^{-j}$ computes the halting problem. A choice is possible with that oracle.
\item On one fixed arc, let the domain be its stable points and take just the ternary predicate
\[
                 \|a-b\|=\|b-c\|.
\]
The first-order theory of this structure is computably many-one equivalent to standard full second-order arithmetic truth.
\end{enumerate}
\end{main}

The last assertion uses all stable points of that arc, with no additional named subset, order, coordinates or distinguished parameters. The two sorts recovered by formulas represent the standard natural numbers and their full power set. A real quantifier is implicit in quantification over the domain of this first-order structure. This explains why that assertion can coexist with a much lower complexity for testing a single rational point.

\subsection{Quadratic fields}

A homogeneous field of degree two has an antipodal time reversal. Also, an invariant embedding of a flow may introduce transverse instability. These issues make it useful to distinguish two degree reductions.

\begin{main}[Two quadratic realizations]\label{mainC}
There is a fixed homogeneous quadratic integer field conserving Euclidean norm for which all admissible escape profiles occur, uniformly, on rationally parametrized arcs of unit equilibria, with ambient perturbations as well as perturbations on the sphere. All the conclusions of Theorem~\ref{mainB} hold for this field.

There is also a fixed homogeneous quadratic integer field conserving norm and volume with a compact invariant submanifold diffeomorphic to a sphere, on which every moving trajectory is periodic. The same profile and decision conclusions hold relative to this submanifold.
\end{main}

For the first field in Theorem~\ref{mainC}, the invariant copy attracts nearby trajectories on its energy sphere. The volume assertion belongs only to the second field. Neither quadratic construction asserts periodicity of all trajectories off the invariant copy. In Section~\ref{sec:euler} we state the resulting stability conclusions for invariant families of incompressible Euler velocities, with the topology and allowed perturbations specified.

\subsection{Why periodic motion suffices}

The central device is a pair of variables that makes a signed excursion in the time coordinate of a simpler system. In the simpler system a monotone variable $u$ ranges between two limits. Its derivative records failures of a family of frequency tests. A second variable $Y$ rotates while $u$ is still between its limits. If a test fails, an integral inequality controls the rotation on \emph{every} time interval. On a successful sample the rotation can reach a half turn. The axis selects the chord achieved by that half turn.

The signed excursion takes the simpler system forward to a turning point and returns along exactly the same segment. The turning points can be adjusted to include any particular finite portion of a successful rotation. A companion coordinate both reverses the time direction and cancels the divergence. There is one subtlety in making this polynomial. An arbitrary positive reparametrization of a divergence-free field need not preserve divergence. A source of narrow periodic pulses whose denominators depend only on first integrals will be essential. We use a quadratic top driven in signed time for this purpose.

\section{Context and dependencies}\label{context}

Decision problems for polynomial differential equations have several different input conventions. Ahmadi and Parrilo~\cite{AP} study complexity and converse Lyapunov questions for polynomial vector fields. Korda~\cite{Korda} establishes undecidability of Lyapunov stability at zero for homogeneous polynomial fields of fixed dimension and odd degree with varying rational coefficients. Shevchenko, Liu and Liu~\cite{SLL} treat global asymptotic stability for homogeneous polynomial fields. Lu~\cite{Lu} treats Lyapunov stability in dimension four. The price paid here for imposing pointwise periodic motion and fixing the field is that the equilibrium changes and the construction does not optimize dimension.

Our results are also distinct from realizing computations by following the trajectory of a specified initial condition. For the latter subject, see the polynomial length model of Bournez, Gra\c ca and Pouly~\cite{BGP} and the construction of Cardona, Miranda and Peralta-Salas~\cite{CMP} in fluid dynamics. Here the query concerns the behavior of all starts near an equilibrium. A family of finite orbit segments carries the information. No nonstationary trajectory in Theorem~\ref{mainA} proceeds through an infinite succession of new configurations without returning.

Questions about computability of global objects in smooth dynamics include those about hyperbolic systems in Gra\c ca, Zhong and Buescu~\cite{GZB} and the noncomputable basin of an analytic system in Gra\c ca and Zhong~\cite{GZ}. A basin measures eventual attraction. In the periodic field every point converging to an equilibrium must be that equilibrium, by periodicity and uniqueness. The profiles measure the diameters of excursions from shrinking neighborhoods instead.

For geometric structures capable of interpreting arithmetic, two useful points of comparison are expansions of the real line in Hieronymi and Tychonievich~\cite{HT} and undecidability in affine geometry in Kuusisto, Meyers and Virtema~\cite{KMV}. In our argument the available structure on the stable set is metric. A collection of angles with finite rational independence prevents unintended midpoint relations. The underlying set must at the same time be presented in the effective class allowed by the dynamical theorem.

For the degree reductions, Torres de Lizaur~\cite[Proposition 2.1]{Torres} embeds polynomial dynamics on a sphere in norm-preserving homogeneous quadratic dynamics, with a divergence assertion for divergence-free inputs. We give an explicit tensor version suited to arithmetic coefficients and chord distances. A separate construction with contracting normal directions is responsible for the ambient conclusion. The only embedding theorem invoked for the fluid application is Tao's theorem~\cite[Theorem 1.1]{Tao}.

The main realization uses the Diophantine representation theorem as stated in Section~\ref{sampling}. We use elementary facts about effective open sets and compact spaces, for which background is provided by Weihrauch~\cite{Weihrauch}, Pauly~\cite{Pauly} and Pauly and Tsuiki~\cite{PT}. We include the required enumeration procedures. We spell out the tree coding for the analytic lower bound and the interpretation of arithmetic to clarify the different quantifiers in the conclusions.

\section{An effective upper bound for escape}\label{upper}

This section applies to arbitrary rational polynomial fields, without any conservation hypothesis. The two issues are the unlimited time in the definition of escape and the need for a uniform open description along the entire arc.

\subsection{Effective conventions}

A name of a real vector $z$ is a sequence of rational vectors with the $n$th term within $2^{-n}$ of $z$. A map is computable if it transforms names of inputs into names of outputs by a uniform algorithm. All uses of names will be extensional, meaning the output value depends only on the input value. We also use the relativized definition for an oracle. Standard background on computable functions and representations can be found in~\cite{Weihrauch}.

Suppose a procedure halts exactly on names of the points of a set $U$, independently of which name of such a point is used. One can enumerate an open presentation of $U$ by running all finite halting traces. A finite list of answers to approximation queries is valid with strict slack on the intersection of the corresponding open approximation balls. Enumerate all rational open boxes with closure in this intersection. Each point covered has a name extending the finite answers. Conversely each point of $U$ has a name with strict slack at every precision, so one of its traces covers it. This argument works relative to a fixed oracle and on subspaces, interpreting open sets relatively.

In particular computable inverse images of effectively open sets are effectively open, uniformly. We will use this assertion both for functions of a real parameter and for finite products of binary sequence spaces. In the latter spaces finite prefixes give the corresponding open neighborhoods. A countable union of uniformly enumerable opens is enumerable by interleaving the enumerations.

\subsection{Finite witnesses to escape}

For a rational open ball $B$ and a rational closed ball $C$ (centers and radii rational), consider the assertion
\[
 \mathcal T(B,C):\qquad
      z\in B,\quad 0\le t<T(z)\quad\Longrightarrow\quad
      \Phi_t(z)\in C .
\]
The quantifiers over $z,t$ are universal. We also allow all starts to be restricted to the invariant unit sphere. A set of natural numbers is called co-enumerable if its complement is computably enumerable.

\begin{lem}\label{test}
For rational polynomial fields the set of ball pairs satisfying $\mathcal T$ is co-enumerable uniformly in the field. This holds also for starts on the invariant sphere.
\end{lem}

\begin{proof}
If containment fails, at some finite time the state is strictly outside $C$. Continuous dependence on compact time intervals and openness of $B$ give the same strict event from a rational start at a rational nonnegative time. On the sphere use a computable dense list of starts given by the rational stereographic parametrization, including the missing pole. In dimension one the unit sphere consists of two rational points. The time can be zero if the violation occurs initially.

For clarity, the semidecision of a strict event at a specified start and time can be obtained without any global growth estimate. For each positive integer $m$ clamp each coordinate of the argument of the polynomial to $[-m,m]$. The resulting field is globally bounded by a computable constant $A_m$ and Lipschitz with a computable constant $L_m\ge1$, using coefficient bounds on the polynomial and its derivative and the nonexpanding clamp. For time $t$ and step length $h=t/N$, the forward Euler polygon for this field has uniform error at most
\[
             A_m h\big(e^{L_m t}-1\big)
\]
on the entire interval. Indeed its derivative differs from the field at its current position by at most $L_m A_m h$ away from the mesh points. Integration and the integral Gronwall inequality give the bound. One may increase the bound rationally.

Require that the polygon, including its error margin, stay strictly inside the clamping box and that the final error ball be disjoint from $C$. These are finite strict tests, using the endpoints of the linear pieces for the box. Passing certifies the original trajectory. Conversely any strict event on a compact segment passes for a sufficiently large $m$ and fine mesh. Interleaving the searches establishes the claim. In particular a finite-time blowup cannot invalidate a certificate of containment in a fixed bounded ball, since it must first leave the ball.
\end{proof}

\begin{prop}\label{necessary}
For a computable arc $E$ the escape profile is admissible, uniformly in the data in the sense of transforming indices. The same assertion holds for a computable family of such arcs.
\end{prop}

\begin{proof}
For rational $s$ with $0<s\le1$, the following is an exact test for $H_E(x)<s$. There is a pair $B,C$ as above, with $C$ of center $b$ and radius $a$, such that
\begin{equation}\label{balltest}
 E(x)\in B,\qquad \mathcal T(B,C),\qquad
             \|E(x)-b\|+a<s .
\end{equation}
A pair satisfying the test gives a neighborhood of the equilibrium and a common upper bound strictly less than $s$. Conversely choose first an upper bound strictly between the profile and $s$ that works in some neighborhood. Since this bound is less than one, truncation of distance does not affect it. Approximate the target center by a rational vector and enlarge the radius within the remaining slack, then take a rational open ball about the point contained in the initial neighborhood.

The middle test in \eqref{balltest} is decidable with $K$ by Lemma~\ref{test}. The other two describe computably open inverse images. Enumerate their intersections for all successful pairs. Finally
\[
 \{(x,y):y>H_E(x)\}=
     \bigcup_{s\in\Q\cap(0,1)}
           \{x:H_E(x)<s\}\times\{y:y>s\},
\]
which gives the required presentation.
\end{proof}

\subsection{Two consequences for the construction}

Let $H_E^\circ$ denote the same expression as \eqref{profile} without truncation. In a compact invariant space its value equals the largest limiting distance obtained along a sequence $z_j\to E(x)$ with arbitrary nonnegative times $t_j$. Indeed every such limit is at most the infimum of the local suprema. For the reverse take starts within $1/j$ and values within $1/j$ of the corresponding suprema. The same description holds when trajectories from a neighborhood lie in a common bounded set. The option $t_j=0$ includes zero among the limits.

For a field homogeneous of degree $q\ge1$, positive dilation satisfies
\begin{equation}\label{scaling}
               \Phi_t(\rho z)=\rho\,\Phi_{\rho^{q-1}t}(z),
                        \qquad \rho>0 .
\end{equation}
This follows by differentiation and uniqueness. Consequently for a norm-preserving homogeneous field and a unit equilibrium the spherical and ambient profiles agree even before truncation. Normalize any sequence of ambient starts radially. The new start converges to the same point, and changing the time by \eqref{scaling} changes the endpoint by a vector of norm at most $|\rho-1|$. This observation will also allow us to establish lower bounds using affine sections.

\section{Sampling with a single integer polynomial}\label{sampling}

To turn the upper bound into a construction we need finite samples that can be certified by ordinary existential integer equations. The strict upper region can involve negative answers from the halting oracle. We will allow an initially proposed open rectangle to be canceled later and require only positive evidence of the cancellations relevant to a finite sample.

\subsection{The grid lemma}

Use an effective enumeration of machines with oracle $K$ listing rational open rectangles, and let $O_i$ be the open union in the square associated to machine $i$. A malformed output can be ignored. Put $D_i=[0,1]^2\setminus O_i$. This notation is defined for all indices and makes no assumption of a hypograph.

\begin{lem}\label{grid}
There is one computably enumerable relation $\mathcal A(i,n,a,c)$ with
\[
             n\ge1,\qquad 0\le a\le n,\qquad 1\le c\le n
\]
such that the following hold for each fixed $i$.
\begin{enumerate}
\item If $(a/n,c/n)$ along accepted tuples has a limit with $n\to\infty$, that limit belongs to $D_i$.
\item For each $(x,y)\in D_i$ with $y>0$, for every sufficiently large $n$ there is an accepted tuple with that denominator and a grid point within $2/n$ of $(x,y)$.
\end{enumerate}
\end{lem}

\begin{proof}
Dovetail the finite computation transcripts yielding a rectangle. Enter a transcript only when every affirmative answer about membership in $K$ has been verified by ordinary enumeration. Cancel it if any negative answer is ever contradicted, including contradictions known by the time of entry. For a fixed finite transcript with only correct answers all affirmative answers eventually receive verification and there is no cancellation. Any surviving transcript has only correct answers. Thus the union of the rectangles of the surviving transcripts is precisely $O_i$.

For a transcript yielding $V$ issue a sequence of bounded open rational rectangles $V'$ with closures inside $V$ and union $V$. Work with ambient rectangles before intersecting the square, so that an open rectangle covering a boundary point can be shrunk around that point. Inherit the cancellation of the transcript. For each $V'$ compute a positive rational lower bound $b(V')$ for the distance from its closure to the complement of $V$.

Assign one slot at each positive integer stage $j$, possibly empty. Place the proposed subrectangles in a queue by effective dovetailing and serve the front entry only when $b(V')>3/j$, leaving a slot empty if necessary. Each entry is eventually served because there are only finitely many earlier entries and each individual delay is finite. Whether a slot has been filled and with which rectangle is known at its stage. Whether it is later canceled need only be enumerable.

Enumerate $(i,n,a,c)$ when every nonempty slot of index at most $n$ whose rectangle contains the point $(a/n,c/n)$ has been canceled. This is an ordinary enumerable event. If a limit were inside $O_i$, one surviving subrectangle would contain a neighborhood of that limit. Its fixed slot precludes all sufficiently late terms in the sequence.

Conversely, for $(x,y)\in D_i$ at positive height take a nearest grid point, choosing a positive second coordinate once $n$ is large enough. Its distance is at most $2/n$. If it belonged to an uncanceled subrectangle with index $j\le n$, the distance from the grid point to the exterior of its parent would exceed $3/j\ge3/n$. That would put $(x,y)$ inside the surviving parent, which is impossible. Thus all relevant slots are eventually canceled and the tuple is enumerated.
\end{proof}

\subsection{From enumeration to frequency tests}

The Davis--Putnam--Robinson--Matiyasevich theorem says that a computably enumerable relation on natural numbers has a representation by existence of a finite tuple of natural numbers satisfying an integer polynomial equation. See Matiyasevich~\cite{DPRM}. Apply it to the relation in Lemma~\ref{grid}. Represent every required nonnegative integer by a sum of four squares and conjoin equations by adding squares. We obtain one nonconstant $P\in\Z[z_1,\ldots,z_m]$ of degree $d\ge1$ such that
\[
 \{(i,n,a,c):\mathcal A(i,n,a,c)\}
  =\{(k_i,k_n,k_a,k_c):k\in\Z^m,\ P(k)=0\}.
\]
The subscripts $i,n,a,c$ denote four \emph{positions} in a tuple, always the same four. No integrality or sign constraint beyond $k\in\Z^m$ is needed on the right. The dimension and degree of this polynomial, though potentially large, are independent of the oracle index.

Write $P^*(r,b)=r^dP(b/r)$ for its polynomial homogenization, where $b\in\R^m$. A clock of frequency $r$ will be compared with frequencies $b_j$ and with three direct frequencies
\begin{align}
 \omega_1&=P^*(r,b),\nonumber\\
 \omega_2&=p b_i-(1-p)r,\label{frequencies}\\
 \omega_3&=x b_n-b_a.\nonumber
\end{align}
For $r\ne0$, the intended exact tests are
\[
        b_j\in r\Z\ \ (1\le j\le m),\qquad
        \omega_1=\omega_2=\omega_3=0.
\]
They encode the sample with $p=1/(i+1)$ and $x=a/n$. Exact tests alone would be inadequate for a statement about open neighborhoods of equilibria. The following lemma explains the scale used in the dynamics.

\begin{lem}[Rounding]\label{round}
Suppose $r\to0$ through nonzero values, $b\to0$, $p\to1/(i+1)$ and $x\to x_0\in[0,1]$. Put $\Delta=|r|^{d+2}$. If all the distances $\dist(b_j,r\Z)$ and all three $|\omega_l|$ are less than $\Delta$, choose a nearest integer tuple $k$ to $b/r$ coordinatewise. Eventually
\[
  k_i=i,\quad P(k)=0,\quad
  |xk_n-k_a|\le C|r|^{d+1}.
\]
In particular $k_n\ge1$, $1\le k_c\le k_n$ and $k_a/k_n\to x_0$.
\end{lem}

\begin{proof}
The entries of $rk$ are bounded and $\|b-rk\|_\infty\le\Delta$. On a common compact box the derivatives of $P^*$ are bounded. Thus
\[
    |r|^d |P(k)|\le (1+C_1)\Delta.
\]
Since $P(k)$ is integral, the right side after dividing by $|r|^d$ forces it to vanish eventually. The remaining direct tests give
\[
   |p(k_i+1)-1|+|x k_n-k_a|\le C_2\Delta/|r|.
\]
The first expression forces $k_i$ to converge to $i$ and hence equal it eventually. The grid constraints hold now by the choice of $P$, and dividing the second expression by $k_n\ge1$ gives convergence of the abscissae.
\end{proof}

\subsection{Calibrating chord distances}

We will actually realize profiles with an untruncated maximum somewhat larger than one. Put
\begin{equation}\label{cal}
        L(t)=\frac{t}{\sqrt{t^2+(1-t)^2}},\qquad
        B_*=\frac{22}{13},\qquad 0\le t\le1 .
\end{equation}
The function $L$ is a computable increasing homeomorphism onto $[0,1]$, as is seen by writing $L(t)$ as the sine of the angle with tangent $t/(1-t)$. The extra range $B_*>1$ will allow us to compensate for the distortion in the quadratic embeddings.

For a desired untruncated profile $H$ into $[0,B_*]$ with effectively open strict upper region relative to $K$ in the corresponding rectangle, use the preimage of that region under
\[
                (x,t)\longmapsto (x,B_* L(t)).
\]
This gives an index $i$ for a set $O_i$ as above, with
\begin{equation}\label{D}
              D_i=\{(x,t):B_*L(t)\le H(x)\}.
\end{equation}
If $H$ originally takes values in $[0,1]$, the strict upper region extends effectively to $[0,B_*]$ by including $y>1$ and using the original relative open rectangles without clipping at the upper edge. This extension handles points with $H=1$ correctly. The same construction works with any strictly increasing computable chord function replacing $B_*L$, provided it starts at zero and ends above one.

\section{A volume-preserving return mechanism}\label{retracing}

The next construction can be used independently of the arithmetic. It converts a family of complete motions with a monotone coordinate into periodic motion, while preserving access to arbitrary finite intervals of the original motions. We give its exact hypotheses because completeness of the original system alone would not guarantee this conclusion.

\subsection{The base motion}

Let $z=(y,u,v)$ consist of a block of real coordinates $y$ and two scalars $u,v$. Consider a smooth autonomous base field $f$, with time variable $\sigma$, on an invariant open region. Suppose it has the following properties.
\begin{enumerate}
\item Every solution is complete in both directions and preserves the Euclidean norm.
\item For a smooth function $Q(z)$ with a positive lower bound along each individual solution,
\[
                u'=Qv^2,\qquad v'=-Quv .
\]
\item The divergence in all base variables is $\Div f=-Qu$.
\end{enumerate}
The lower bound for $Q$ may shrink to zero across a family of different orbits. The number $R=(u^2+v^2)^{1/2}$ is conserved. When $v(0)\ne0$, the variable $v$ keeps its sign and
\begin{equation}\label{monotone}
 \frac{1}{R}\operatorname{arctanh}\frac{u(\sigma)}R
 =
 \frac{1}{R}\operatorname{arctanh}\frac{u(0)}R+
      \int_0^\sigma Q(z(s))\dd s .
\end{equation}
Indeed the derivative of the left side is $u'/(R^2-u^2)$. In particular $u$ increases from $-R$ to $R$ and $|v|$ rises from zero to $R$ and decreases to zero. The rising and falling portions have nonzero derivative everywhere except at their common endpoint.

\subsection{An extension by two variables}

Add two real coordinates $\xi,\eta$ and define a field $g$ by
\begin{equation}\label{extension}
   \dot z=\xi f(z),\qquad
   \dot\xi=-\eta^2 Qu,\qquad
   \dot\eta=\xi\eta Qu .
\end{equation}
It has first integrals
\begin{equation}\label{integrals}
       \|z\|^2,\qquad J^2=\xi^2+\eta^2,\qquad C=\eta v .
\end{equation}
These follow by direct differentiation. In particular the two terms in the derivative of $\eta v$ cancel with opposite signs. The divergence is
\[
       \Div g=\xi\Div f+0+\xi Qu=0.
\]
Multiplication by a smooth first integral $a$ preserves this divergence identity since $\Div(ag)=a\Div g+Da[g]$. When $a$ is nonzero on an orbit it changes the time scale by a constant on that orbit.

\begin{prop}[Retracing]\label{ret}
With the above hypotheses and any integer $k\ge1$, every nonconstant solution of $C^{2k}g$ is periodic and conserves Euclidean norm. Conversely, let a positive base time $S<\infty$ be given for any base start with $v(0)\ne0$. There are arbitrarily small extra initial coordinates $(\xi,\eta)$ such that the forward extended trajectory follows the prescribed base segment up to $S$ after an increasing time change.
\end{prop}

\begin{proof}
For $C=0$ the multiplied field is zero. Otherwise we may first study $g$. Write $z_b(\sigma)$ for the base solution through the initial base point, $v_b(\sigma)$ for its $v$ coordinate. The projection of an extended solution has the form $z_b(\sigma)$ where
\[
                     \dot\sigma=\xi,\qquad \sigma(0)=0.
\]
This follows by the chain rule and uniqueness, even when $\xi$ changes sign. The extended solution cannot cease to exist at a finite time. Indeed $|\xi|\le J$, so on any bounded time interval the base remains in the compact image of a bounded closed interval of base times and the new pair lies on a fixed circle.

The integrals give
\begin{equation}\label{turn}
            \dot\sigma^2=J^2-C^2/v_b(\sigma)^2 .
\end{equation}
If $|C|=JR$, equality holds in both $|\eta|\le J$ and $|v|\le R$. Thus $\xi=u=0$, and \eqref{extension} is stationary. Otherwise $0<|C|/J<R$. The allowed interval is exactly $[s_-,s_+]$ where $|v_b|$ takes the value $|C|/J$ on its two monotone portions. The right side of \eqref{turn} is positive inside and has simple zeros at the endpoints. The travel time for a full passage is
\[
       \int_{s_-}^{s_+}
         \frac{\dd s}{\sqrt{J^2-C^2/v_b(s)^2}},
\]
finite by the local inverse square root estimates at the two ends. At the left endpoint $u<0$ gives $\dot\xi>0$ and at the right endpoint $u>0$ gives $\dot\xi<0$. These strict inequalities force reversal even if the initial state is a turning point. Two passages restore the entire state because $z=z_b(\sigma)$, $\eta=C/v_b(\sigma)$ and the magnitude and sign of $\xi$ return. Multiplication by $C^{2k}$ preserves periodicity.

For the converse fix $J>0$ as small as desired. Choose
\[
                0<|C|/J<\min_{[0,S]}|v_b|.
\]
Set $\eta(0)=C/v_b(0)$ and take the positive root for $\xi(0)$ from \eqref{turn}. On the specified segment the right side of \eqref{turn} is bounded below by a positive constant. The segment is reached in finite positive time and the added coordinates stay within distance $J$ of zero.
\end{proof}

\subsection{Why the degeneracies matter}

The factor $C^{2k}$ enforces exact stationarity on the entire locus where the return argument might fail. For example, at $\eta=0$ the unmultiplied equations allow $\xi$ to be constant and the projected motion to continue forever in one direction. There is no reason for this projected orbit to be periodic. Nor would an a priori bound on the lengths of the projected segments suffice. We need the freedom to choose $C/J$ arbitrarily small after the segment has been specified. This choice determines how close the motion comes to the endpoints $u=\pm R$.

Another useful consequence of the proof is that the net motion in any additional base coordinate depends only on the signed time $\sigma$. In particular a bound on a rotation angle accumulated over every base interval controls the distance on the extended trajectory for arbitrarily many periods. Bounding the absolute variation in physical time would not have this effect. A nonconstant periodic trajectory generally has infinite total variation on the positive time axis.

\section{The polynomial system}\label{system}

We now specify all the base coordinates. All coefficients other than those arising from a common clearing of denominators will be rational. The only non-explicit integer polynomial needed is the fixed polynomial $P$ representing the enumerable grid relation. The construction works with any choice representing that relation.

\subsection{Frozen parameters and oscillators}

Use two frozen real pairs $B,X$ and read
\begin{equation}\label{read}
            p=\frac{B_1}{1+B_2},\qquad
            x=\frac{X_1}{1+X_2}.
\end{equation}
Use also frozen real coordinates $r,b_1,\ldots,b_m,A,s$, and put $\delta=s^2$. First restrict to
\[
          (1+B_2)(1+X_2)s\ne0 .
\]
In particular $\delta>0$. Choose one even integer $M>d+2$, using the degree in Section~\ref{sampling}. A complex variable denotes two real coordinates with the usual Euclidean metric. Take one carrier $w$, one oscillator $Z_j$ for each of the $m$ tuple coordinates and three oscillators $W_l$ for the direct tests \eqref{frequencies}, with equations
\begin{equation}\label{osc}
       w'=\ii r w,\qquad Z_j'=\ii b_j Z_j,\qquad
       W_l'=\ii\omega_l W_l .
\end{equation}
All their moduli are constant and their phases are independent at the initial time. The estimates below must include arbitrary phases and amplitudes, including zero.

\subsection{A periodically driven top}

Take three real variables $\ell=(\ell_1,\ell_2,\ell_3)$ obeying
\begin{equation}\label{top}
 \ell'=\frac{r\im w}{\delta}
       (-\ell_2\ell_3,-\ell_1\ell_3,2\ell_1\ell_2),
               \qquad U=\ell_1^2 .
\end{equation}
The quadratic vector on the right without the coefficient is an Euler top in principal coordinates. Its dot product with $\ell$ is zero and each component is independent of its corresponding coordinate. Thus \eqref{top} preserves $\|\ell\|$ and has zero divergence in its three variables.

\begin{lem}\label{topperiod}
When $r\ne0$ the full top state is periodic with $2\pi/|r|$ as a period, for every initial value. If $r>0$, $w(0)=\alpha>0$ is real and $\ell(0)=(\beta/\sqrt2,\beta/\sqrt2,0)$ with $\beta>0$, then
\begin{equation}\label{pulse}
 U(\sigma)=\frac{\beta^2}{2}\sech^2
       \left(\frac{\alpha\beta}{\delta}(1-\cos(r\sigma))\right).
\end{equation}
\end{lem}

\begin{proof}
The autonomous top is complete by norm preservation. Its signed time in \eqref{top} is the integral of $r\im w/\delta$, which vanishes over every complete carrier period. This proves the first assertion even if some orbits of the autonomous top have no period. Under the stated initial conditions its signed time from zero is
\[
               \tau=\alpha(1-\cos(r\sigma))/\delta .
\]
The diagonal $\ell_1=\ell_2$ is invariant. There $\mathrm d\ell_3/\mathrm d\tau=\beta^2-\ell_3^2$, so $\ell_3=\beta\tanh(\beta\tau)$ and $\ell_1=\ell_2=(\beta/\sqrt2)\sech(\beta\tau)$. This gives \eqref{pulse}.
\end{proof}

In the exact sample construction the weight $U$ will be concentrated near carrier phase zero. For estimates at all other starts we will only use nonnegativity, boundedness and periodicity. The separation between these two uses is important. No tuning of the initial top state is assumed for the upper bound.

\subsection{The monotone pair and the rotating output}

Define the positive function
\begin{align}
 Q={}&\delta^2+A^2r^{M+2}U
       + U\sum_{j=1}^m |Z_j-A|^2
       +\sum_{l=1}^3 |W_l-A|^2 .\label{Q}
\end{align}
Here $A$ in a complex coordinate means $(A,0)$. In the notation of Section~\ref{retracing} prescribe
\[
                    u'=Qv^2,\qquad v'=-Quv.
\]
Finally take $Y\in\R^3$, with
\begin{equation}\label{Y}
    D=(b_c,0,b_n-b_c),\qquad
    Y'= A^2 r^M b_n Uv^2\,D\times Y.
\end{equation}
The vector $D$ is frozen. The real scalar multiplying the skew map $D\times(\cdot)$ is independent of $Y$. In particular $\|Y\|$ is constant, and the rotation through a signed time interval is given by integrating that scalar, multiplying by $\|D\|$ when using a unit axis.

Denote the whole base field by $f$. The oscillator equations, the top, the output rotation and the frozen coordinates have zero divergence in their respective variables. Although there are cross derivatives, the trace of the Jacobian is the sum of these block traces and the contribution from $u,v$. As $Q$ is independent of $u,v$, the latter contribution is $-Qu$. Every evolving block has constant norm. Solutions are complete since the denominators are nonzero frozen constants and all states remain in a compact set for fixed initial data. Also $Q\ge\delta^2>0$. Consequently all the hypotheses of Proposition~\ref{ret} hold.

\subsection{Polynomial extension and homogeneity}

Use \eqref{extension} for this base, and multiply the resulting right side by
\begin{equation}\label{mult}
       (\eta v)^{2k}\,s^4(1+B_2)^2(1+X_2)^2 ,
                     \qquad k\ge1.
\end{equation}
The denominators in \eqref{top} and \eqref{read} each occur only to the first power in the vector field, since the direct frequencies occur only in \eqref{osc}. Thus after cancellation we have a polynomial field $F_{\rm aff}$ which vanishes wherever $s(1+B_2)(1+X_2)=0$. It also vanishes wherever $\eta v=0$. All remaining factors in \eqref{mult} after the power of $\eta v$ are frozen and positive on the working region. The norm and divergence identities hold there and then everywhere by polynomial identity. Every moving orbit remains in that region, with all factors of the multiplier fixed and nonzero.

Write $z_*$ for the complete affine vector including $\xi,\eta$. Adjoin a frozen real coordinate $h$ and, for an integer $N$ larger than the degree of $F_{\rm aff}$, set
\begin{equation}\label{hom}
           F(h,z_*)=\big(0,h^N F_{\rm aff}(z_*/h)\big),
\end{equation}
using the polynomial extension at $h=0$. Increase $N$ if necessary so $N\ge4$. The extension vanishes at $h=0$. Off that hyperplane the normalized affine vector evolves at constant speed factor $h^{N-1}$. A negative factor reverses time, which preserves the periodicity conclusion. The divergence is $h^{N-1}\Div F_{\rm aff}=0$ and the dot product with $(h,z_*)$ is zero. Clear rational constants by a common positive integer, which will be implicit hereafter.

\begin{prop}\label{fieldproperties}
The field \eqref{hom} is homogeneous and integral after this clearing. Every orbit is complete, stationary or periodic. It preserves Euclidean volume and the induced area measure on every centered sphere. At every point with $h\ne0$ and $\eta=v=0$ all its derivatives of total order less than $4k$ vanish.
\end{prop}

\begin{proof}
Only the measure and derivative assertions still require comment. Norm conservation gives completeness. The determinant of the derivative of the flow satisfies the scalar variational equation with coefficient the divergence along the trajectory and initial value one. Thus the determinant is one at every time. Integrating a compactly supported continuous function in polar coordinates and inserting arbitrary radial test factors shows invariance of its spherical integral for almost every radius. The integral is continuous in the positive radius, so the equality holds for every positive radius. Lastly both variables $\eta$ and $v$ divide the field to order at least $2k$ in \eqref{mult}, and this persists under \eqref{hom}. The product rule gives the asserted vanishing.
\end{proof}

\subsection{The test arcs}

Define
\[
     b_0(t)=\frac{(2t,1-t^2)}{1+t^2},\qquad
     h_*=\frac4{13},\qquad y_*=\frac{11}{4}.
\]
Here $b_0$ is a pair parametrization, separate from the tuple coordinates $b_j$, $1\le j\le m$. For $i\ge0$ let the affine state $e_i(x)$ have
\begin{equation}\label{arc}
      B=b_0(1/(i+1)),\quad X=b_0(x),\quad
      Y=(0,0,y_*),
\end{equation}
and all other entries zero. The homogeneous test arc is
\[
                       E_i(x)=(h_*,h_*e_i(x)).
\]
It consists of equilibria and has squared norm
\[
       h_*^2(1+1+1+y_*^2)=(48+121)/169=1.
\]
The readout in \eqref{read} recovers both parameters. The largest homogeneous chord possible in the output block alone is $2h_*y_*=B_*$, explaining the scale in \eqref{cal}. The second component of $b_0(t)$ is nonnegative for $0\le t\le1$, so the denominators in the readout are bounded away from zero at these arcs.

\section{Uniform bounds on all unintended excursions}\label{detune}

Fix $i$ and $x_0\in[0,1]$. In any sequence of starts tending to $E_i(x_0)$ we may assume $h>0$ and dehomogenize. The affine states then tend to $e_i(x_0)$. Every block other than $Y$ stays uniformly near its test value, regardless of elapsed time. Indeed the nonzero input blocks $B,X$ are frozen and all evolving blocks except $Y$ have initial norm tending to zero and keep that norm. The output differs from the rotation of $(0,0,y_*)$ by at most the initial error in that vector, by orthogonality. After returning to homogeneous coordinates its contribution to the distance is $h_*$ times the affine chord, up to an error tending uniformly to zero.

Stationary trajectories can contribute no positive limiting escape. For moving trajectories, Section~\ref{retracing} shows that it is enough to bound the rotation accumulated on an arbitrary signed base segment from time zero. We can assume $r\ne0$, since at $r=0$ the output is fixed. For all sufficiently near starts $|r|<1$ and $0\le U\le1$ by the top norm bound.

\subsection{A discrepancy estimate over every interval}

In the following lemma write $\Delta=|r|^{d+2}$ as in Lemma~\ref{round}. Call a base start detuned if at least one of the inequalities
\begin{equation}\label{failure}
 \dist(b_j,r\Z)\ge\Delta,\qquad |\omega_l|\ge\Delta
\end{equation}
holds for some $j$ or $l$. The definition uses only frozen data.

\begin{lem}\label{discrep}
There is an absolute constant $C_0$ such that on a detuned orbit, for every finite interval $I$ of base times,
\[
      \int_I Q\dd\sigma\ \ge\
      A^2\left(\int_I U\dd\sigma-C_0/\Delta\right).
\]
\end{lem}

\begin{proof}
For a positive measure $\mu$ of mass $m_0>0$ and a unit phase $\exp(\ii\theta)$, completion of the square for $z\in\C$ gives
\begin{align}
 \int |z e^{\ii\theta}-A|^2\dd\mu
 &\ge A^2\left(m_0-\frac{|\int e^{\ii\theta}\dd\mu|^2}{m_0}\right)
 \nonumber\\
 &\ge A^2\left(m_0-\left|\int e^{\ii\theta}\dd\mu\right|\right).
 \label{complete}
\end{align}
The final bound holds also for zero mass. If a direct frequency fails, use $\dd\mu=\dd\sigma$ on $I$ with $\theta=\omega_l\sigma$. The primitive bound $2/|\omega_l|$ for its exponential integral and the inequality $U\le1$ give the assertion using the corresponding $W_l$ term of \eqref{Q}.

For a failed tuple frequency use $\dd\mu=U\dd\sigma$ on $I$, $\theta=b_j\sigma$, and put $T=2\pi/|r|$. The function $U$ repeats every $T$ by Lemma~\ref{topperiod}. Split $I$ from its left endpoint into $n$ full periods and one remainder of length less than $T$. The integral of $Ue^{\ii b_j\sigma}$ over the full periods is the integral over one of them times
\[
                 \sum_{\nu=0}^{n-1} e^{\ii\nu b_j T}.
\]
Its modulus is bounded by $T$ times $2/|1-e^{\ii b_j T}|$. For a real number $z$,
\[
         |1-e^{2\pi\ii z}|=2|\sin(\pi z)|
                   \ge 4\dist(z,\Z),
\]
by concavity on a half period. Thus the geometric factor is at most $|r|/(2\Delta)$. The remaining partial integral costs at most $T\le2\pi/\Delta$. This proves the bound by \eqref{complete} and the nonnegativity of all summands of $Q$.
\end{proof}

The estimate is insensitive to the size of $I$. In particular its additive error does not grow with the number of complete periods, and it allows the initial phase of every oscillator to be chosen adversarially. A bound valid only for the limiting mean of an oscillator would leave arbitrarily long finite excursions uncontrolled.

\subsection{Use of the monotone pair}

\begin{lem}\label{weighted}
Under the hypotheses of Lemma~\ref{discrep} the angle of rotation on any finite base interval $I$ has magnitude at most
\[
         |r|^M|b_n|\,\|D\|
             \left(2R+C_0 A^2 R^2/\Delta\right).
\]
In particular the output displacement tends uniformly to zero along detuned starts tending to the test point.
\end{lem}

\begin{proof}
When $v=0$ identically the output is frozen. Otherwise, on the entire base orbit $v^2$ has interval superlevel sets by \eqref{monotone}. For each $a\in[0,R^2]$ apply Lemma~\ref{discrep} on $I\cap\{v^2>a\}$, treating an empty set by the trivial inequality. Integrating over $a$ and using
\[
           v^2(\sigma)=\int_0^{R^2}{\bf 1}_{v^2(\sigma)>a}\dd a
\]
yields
\[
        A^2\int_I Uv^2\dd\sigma
          \le\int_I Qv^2\dd\sigma+C_0 A^2 R^2/\Delta
          \le2R+C_0 A^2 R^2/\Delta .
\]
For the last step $Qv^2=u'$ and $u\in[-R,R]$. Integrating \eqref{Y} gives the angle bound. All initial quantities are bounded near the test point, $r\to0$ and $M>d+2$, so the bound tends to zero. The displacement of a vector of bounded norm under rotation through an angle tending to zero tends to zero as well.
\end{proof}

\subsection{Rounding and selection of the limiting chord}

Fix a code satisfying \eqref{D}. Suppose a sequence of starts and times gives a positive limiting escape distance from $E_i(x_0)$. By passing to a tail we can exclude stationary states, $r=0$, and all failures in \eqref{failure}. Indeed any infinite subsequence in these cases would have limiting displacement zero. Apply Lemma~\ref{round} to the remaining starts. We obtain integral tuples $k$ with $k_i=i$ and $P(k)=0$, and with
\[
        n=k_n\ge1,\qquad 0\le k_a\le n,\qquad 1\le k_c\le n.
\]
It is still necessary to prove that $n$ tends to infinity. Witness coordinates can be arbitrarily large even for an input tuple of small height.

\begin{lem}\label{boundedn}
For all moving starts with $r\ne0$ the absolute angle swept between the initial base point and any point on its extended orbit is bounded by
\[
                        2R |b_n|\|D\|/r^2.
\]
In the rounded case a subsequence of bounded $n$ gives vanishing displacement.
\end{lem}

\begin{proof}
The second term of \eqref{Q} gives $A^2r^{M+2}U\le Q$. Multiply by $v^2$, integrate over the base interval joining the two times and use $\int Qv^2\le2R$. This proves the bound directly, with no division by $A$. On a subsequence of bounded $n$, the entries $b_n/r$ and $b_c/r$ are bounded by the rounding estimate since $k_c\le n$. Thus $\|D\|/|r|$ is bounded, whereas $R\to0$.
\end{proof}

We now have $n\to\infty$. The grid points satisfy $k_a/n\to x_0$. Pass to a subsequence with $k_c/n\to t\in[0,1]$. Lemma~\ref{grid} gives $(x_0,t)\in D_i$. Moreover
\[
              \frac{D}{rn}\longrightarrow (t,0,1-t),
\]
a nonzero vector including at both endpoints. The perpendicular component of the vector $(0,0,y_*)$ to the axis $D$ has length $y_* |b_c|/\|D\|$. Its greatest possible displacement under rotation about that axis is twice this length. The homogeneous limiting displacement is therefore at most
\[
      2h_* y_* \lim\frac{|b_c|}{\|D\|}
                           =B_* L(t)\le H(x_0).
\]
This applies to every positive limiting distance. The sequential characterization after Proposition~\ref{necessary} proves the untruncated upper bound.

\section{Attaining every prescribed chord}\label{attain}

It remains to show that the successful samples can lead to half turns. The arithmetic witnesses may grow arbitrarily fast and no estimates on their growth are required. We will decrease the pulse width only after choosing the witnesses and all the other small amplitudes.

\subsection{A sequence of exact starts}

Fix $x_0$ with $H(x_0)>0$. By Lemma~\ref{grid} and \eqref{D} take a sequence of accepted grid points converging to
\[
              \left(x_0,L^{-1}\big(H(x_0)/B_*\big)\right),
                     \qquad n\to\infty.
\]
For each choose an integral witness $k$ with $k_n=n$, $k_i=i$ and $P(k)=0$. Choose a positive $r$ so small that $r,b=rk$ tend to zero along this sequence. For instance $r\le1/(n(1+\|k\|))$ suffices. Use $B=b_0(1/(i+1))$ and $X=b_0(k_a/n)$. All three direct frequencies vanish and every $b_j/r$ is an integer.

Choose positive $A,\alpha,\beta$ tending to zero. Set $Z_j(0)=W_l(0)=A$ for every $j,l$, set $w(0)=\alpha$ and take the initial top in Lemma~\ref{topperiod}. The $W_l$ terms vanish identically. All other terms of $Q$ are periodic in the base time with period $T=2\pi/r$. We next examine the integrated cost over this period.

\begin{lem}[Concentration]\label{concentrate}
For the choices just made, freeze one sample and let $\delta\downarrow0$. Put
\[
         m_\delta=\int_0^T U\dd\sigma,\qquad
         q_\delta=\int_0^T Q\dd\sigma .
\]
Then $m_\delta>0$, $m_\delta\to0$ and
\[
                 \frac{q_\delta}{m_\delta}\longrightarrow
                              A^2r^{M+2}.
\]
\end{lem}

\begin{proof}
By \eqref{pulse} the weight is positive and bounded by $\beta^2/2$, tending to zero except at the endpoints of this period. Dominated convergence applies. For $0\le r\sigma\le\sqrt{\delta}$ the argument of $\sech$ is at most $\alpha\beta/2$ by the cosine bound. Therefore
\[
            m_\delta\ge \frac{\beta^2}{2r}
                       \sech^2(\alpha\beta/2)\sqrt\delta
\]
for small $\delta$. In particular $\delta^2T/m_\delta\to0$.

On the complement of any open neighborhood of the zero phase modulo $2\pi$, $1-\cos(r\sigma)$ has a strictly positive lower bound. The inequality $\sech z\le2e^{-z}$ for $z\ge0$ gives exponential decay there in $1/\delta$. After normalization by $m_\delta$ the mass outside the neighborhood tends to zero. Each of the finitely many continuous functions
\[
        |Z_j(\sigma)-A|^2=A^2|e^{\ii k_j r\sigma}-1|^2
\]
vanishes at that phase. Its integral against $U\dd\sigma/m_\delta$ tends to zero by first making the function small on a neighborhood and then letting $\delta$ decrease. Substitution in \eqref{Q} proves the claimed limit.
\end{proof}

\subsection{A finite lower bound}

Take $u(0)=0$, $v(0)=R=n^{-1/2}$ and $Y(0)=(0,0,y_*)$. Choose $\delta>0$ for this sample small enough that
\begin{equation}\label{choose}
        \delta<1/n,\qquad
        q_\delta\le1/(4R),\qquad
        q_\delta\le2 A^2 r^{M+2} m_\delta .
\end{equation}
This is possible by Lemma~\ref{concentrate} since its limiting ratio is positive for each sample. Put $s=\sqrt\delta$. No lower bound uniform in $k$ for a positive permissible $\delta$ has been used.

For the first $N_0=\lfloor 1/(2R q_\delta)\rfloor$ complete periods,
\[
      0\le u(\sigma)\le R^2 N_0 q_\delta\le R/2 ,
      \qquad v^2(\sigma)\ge 3R^2/4 .
\]
Indeed $u$ is nondecreasing and $u'\le R^2Q$. The second bound in \eqref{choose} implies $N_0\ge1/(4R q_\delta)$. Since $b_n=rn>0$, the oriented angle from \eqref{Y} is nondecreasing and by the end of these periods is at least
\begin{align*}
 &A^2 r^M |b_n|\|D\|\ \frac{3R^2}{4}
                    \frac{m_\delta}{4R q_\delta}\\
 &\qquad\ge\frac{3R |b_n|\|D\|}{32r^2}
       \ \ge\ \frac{3R n^2}{32\sqrt2}.
\end{align*}
The last inequality uses $k_c^2+(n-k_c)^2\ge n^2/2$. This bound tends to infinity, and so the angle reaches $\pi$ in finite base time for each sufficiently late sample.

By Proposition~\ref{ret} this segment occurs in an extended trajectory with new initial coordinates tending to zero, for instance with $J\le1/n$. The actual physical time may be large because of \eqref{mult}, but every factor there is nonzero and constant along this orbit. Take $h=h_*$ as in \eqref{arc}. The resulting ambient initial points tend to $E_i(x_0)$. At the half turn the limiting homogeneous chord is
\[
           \lim B_* L(k_c/n)=H(x_0).
\]
The same is true on the unit sphere by \eqref{scaling}. At points of height zero the upper bound alone gave the desired equality.

\begin{proof}[Proof of Theorem~\ref{mainA}]
Proposition~\ref{necessary} proves necessity. Equations \eqref{osc}, \eqref{top}, \eqref{Q}, \eqref{Y}, \eqref{extension}, \eqref{mult} and \eqref{hom} specify a fixed field with the properties in Proposition~\ref{fieldproperties}. Section~\ref{detune} and the lower bound just proved realize every admissible function, by the effective choice \eqref{D} and the arcs \eqref{arc}. All restrictions on the small real parameters entered only in choosing trajectories to witness a limit. The field coefficients and the arc descriptions require none of those parameters.
\end{proof}

\section{The exact complexity of stability}\label{complexity}

In this section all point and arc inputs refer to a single fixed field. We will state the dependence of the proofs on the geometry of the arcs so the same conclusions apply to the quadratic versions.

\subsection{Stable parameter sets}

An effective $G_\delta$ set relative to $K$ is an intersection of a uniformly $K$-effectively open sequence. Proposition~\ref{necessary} gives such a presentation of the stable parameters of any computable arc, by intersecting the conditions $H_E<1/j$ over positive integers $j$.

\begin{prop}\label{stableg}
Every effective $G_\delta$ set relative to $K$ is exactly the stable parameter set of some arc $E_i$ of Theorem~\ref{mainA}, uniformly from the open sequence. This holds in the ambient and spherical senses simultaneously.
\end{prop}

\begin{proof}
Given $U_j$, $j\ge1$, prescribe
\[
 H(x)=\sup\big(\{0\}\cup\{1/j:x\notin U_j\}\big).
\]
The positive values form a strictly decreasing sequence of possibilities tending to zero. At any positive rational level $t$,
\[
                  \{H<t\}=\bigcap_{1/j\ge t} U_j .
\]
This finite intersection is effectively open relative to $K$, uniformly in $t$. Taking the union of $\{H<t\}\times\{y:y>t\}$ over positive rational $t$ gives the desired strict upper region. Theorem~\ref{mainA} applies and the zero set is exactly $\bigcap_j U_j$.
\end{proof}

For example the irrational parameters form such a set, by excluding the effectively listed rational parameters one at a time. An arc can therefore have a dense set of stable points and no stable rational parameter. It can also have a dense set of unstable points with escape heights tending to zero along any sequence of pairwise distinct exceptional parameters. The choice $U_j=[0,1]\setminus\{q_j\}$, with $(q_j)$ a nonrepeating enumeration of the rationals in the interval, gives both features together.

The profile construction also separates testing stability from computing the numerical size of an escape. A real in $[0,1]$ is upper semicomputable relative to $K$ if the rational numbers strictly above it are enumerable in that oracle. At any computable query point this is an upper bound on the complexity of its escape value by \eqref{balltest}. Every such number occurs, even at a rational unit point, by using a constant profile. These assertions concern the value as a real number, independently of which presentations as decreasing sequences of upper bounds are chosen.

\subsection{Point tests and rational witnesses}

For the point test one can encode a rational vector by a finite list of numerators and positive denominators. Membership in the unit sphere and vanishing of the fixed field are decidable preliminary checks. For the arc test the domain consists of all indices of the sequence, including indices that arose from oracle programs whose opens may fail to be complements of hypographs. Every one still names a well-defined equilibrium arc by \eqref{arc}. The upper bounds below apply to all such indices.

\begin{prop}\label{pointtest}
The set of rational unit equilibria at which stability holds is $\Pi^0_3$-complete. Hardness already holds at the first endpoint of an input arc.
\end{prop}

\begin{proof}
At each positive integer precision, \eqref{balltest} is an existential test over rational balls with a co-enumerable containment condition. For rational input the strict metric tests are decidable by comparing rational squared distances with squares of positive rational bounds. Thus requiring the test to pass at every precision is $\Pi^0_3$.

Given a $\Pi^0_3$ condition on $e$ with recursive matrix $R$,
\[
                    \forall j\ \exists a\ \forall b\
                            R(e,j,a,b),
\]
take $U_{j+1}$ to be the full interval if the inner two quantifiers hold and empty otherwise. An oracle for $K$ decides $\forall b\,R(e,j,a,b)$ for each fixed triple by testing a search for a counterexample. Searching through $a$ therefore enumerates the required open set relative to $K$. The indices of these oracle programs are produced without querying $K$. Apply Proposition~\ref{stableg} and take $x=0$. The resulting rational unit point is stable exactly on the original predicate.
\end{proof}

One can ask for a rational stable point anywhere on an arc. In this question a point with rational coordinates and one with rational parameter are equivalent, since the parameter is recovered by \eqref{read} after dividing the coordinates by $h_*$. The distinction between a rational witness and an arbitrary real witness has an exact effect.

\begin{prop}\label{rational}
The set of arc indices admitting a stable point with rational coordinates is $\Sigma^0_4$-complete.
\end{prop}

\begin{proof}
One existential integer quantifier for the rational parameter followed by the point test proves membership. For hardness, start with an arbitrary predicate
\[
         \exists n\ \forall j\ \exists a\ \forall b\
                           R(e,n,j,a,b)
\]
with recursive matrix. Put $x_n=1/(n+2)$. The set $\{x_n:n\in\N\}\cup\{0\}$ is effectively closed and an effective $G_\delta$. For example shrinking rational neighborhoods of the finitely many initial points and an interval covering the remaining tail, with radii and tail bound tending to zero, give the required open sequence. Remove zero by another open test.

Choose disjoint rational open intervals $I_n$ isolating each $x_n$, using the adjacent midpoints. For each $j$ enumerate the union of those $I_n$ for which $\exists a\,\forall b\,R(e,n,j,a,b)$ holds. As in Proposition~\ref{pointtest} this is uniform with oracle $K$. Intersecting all the tests leaves precisely the points $x_n$ witnessing the inner condition for every $j$. Proposition~\ref{stableg} produces the desired arc. All surviving parameters are rational, so the same reduction would work on this family even if arbitrary real points were allowed.
\end{proof}

\subsection{Arbitrary real witnesses}

A tree on $\N$ is a prefix-closed subset of the finite strings of natural numbers. A branch is an infinite sequence all of whose prefixes belong to the tree. In contrast to trees on a fixed finite alphabet, having arbitrarily long finite strings in a tree on $\N$ does not suffice for a branch. This distinction is the reason for the variable-length blocks used below.

\begin{lem}[Effective tree form]\label{tree}
For every lightface analytic predicate $P(e)$ there are uniformly recursive trees $T_e$ on $\N$ such that $P(e)$ holds if and only if $T_e$ has a branch.
\end{lem}

\begin{proof}
Write $P(e)$ as an existential function quantifier followed by an arithmetical formula. Put the latter in prenex form. Represent each existential number after universal numbers by a choice function of its earlier universal arguments. This is valid in the standard model, since for true instances one can always choose the least successful witness for the remaining formula. Encode the original function and the finitely many new functions together in one function $g$ using computable tupling. What remains is a family of recursive oracle tests indexed by finite tuples of universal arguments, required to pass for all tuples. For total $g$ the matrix tests terminate, since one may use a quantifier-free arithmetic matrix with evaluations of the functions.

For a finite string of length $k$, run the first $k$ tests for at most $k$ steps, answering queries below $k$ from that string and suspending a test at a query outside it. Reject the string if a failure was observed. A failure persists on extensions, so acceptance defines a recursive tree. On a total branch every test terminates with finitely many queries and is eventually checked to completion. Thus the branches are exactly the functions passing all tests.
\end{proof}

\begin{prop}\label{realtest}
The set of indices of arcs containing some stable point is $\Sigma^1_1$-complete.
\end{prop}

\begin{proof}
Quantify over a Cauchy name of $x\in[0,1]$. Validity of a fast Cauchy name, membership in the interval and the strict comparisons in \eqref{balltest} are arithmetical on this name. The containment test uses only the field and rational balls. Thus the existence question is lightface analytic.

For hardness, given $T_e$ from Lemma~\ref{tree}, encode a string $(n_0,\ldots,n_{j-1})$ as the ternary prefix
\[
                   0^{n_0}2\ 0^{n_1}2\cdots 0^{n_{j-1}}2 .
\]
First require membership in the middle-thirds Cantor set. Its finite closed interval approximations, enlarged by radii tending to zero, give a uniform open presentation of this requirement as an intersection. For each $j\ge1$ require membership in a Cantor cylinder for a string in $T_e$ of length $j$. The cylinders are open relative to the Cantor set, uniformly, by the gaps separating the closed construction intervals at every finite depth. Thus the requirement is induced by an enumerable union of ordinary open intervals.

A point meeting all these tests has infinitely many completed blocks. Its ternary expansion in digits zero and two is unique among such expansions, by positive gaps at first difference. Consequently the accepted prefixes are compatible and give a branch through $T_e$. Conversely a branch gives a point satisfying all the tests. Apply Proposition~\ref{stableg} to the resulting effective $G_\delta$ set, which in this case needs no oracle in its open sequence.
\end{proof}

The tree proof is a direct effective version of the descriptive-set-theoretic relation between analytic sets and projections of closed sets. For the general theory see Kechris~\cite{Kechris}. The analytic complexity here concerns existence on a specified compact arc. Compactness does not force the stable subset of that arc to be closed.

\subsection{An arc with no computable stable parameter}

The previous construction can be specialized without completeness theory. Fix an effective enumeration of programs computing partial binary-valued functions. At each index $j$ where program $j$ halts on input $j$ with bit $b$, forbid sequences having bit $b$ at position $j$. These forbidden cylinders have an ordinary effective enumeration. The remaining closed subset of binary sequence space is nonempty, since one can choose the opposite bit at each constrained coordinate and choose zero at the others. It contains no computable sequence by the diagonal condition.

Embed these sequences as ternary strings of zeros and twos. At stage $k$ take the finite union of Cantor construction intervals at depth $k$ satisfying all restrictions seen by time $k$ that concern those digits. Their intersection is the desired compact set, and expanding the finite unions by $2^{-k}$ gives an effective $G_\delta$ presentation with the same intersection. Every computable point in this set would compute all its digits by the gaps, a contradiction. Proposition~\ref{stableg} now gives an arc with a nonempty compact stable subset containing no computable point. Indeed the readout \eqref{read} is computable on the arc, so a computable equilibrium there would yield a computable parameter.

\section{Stability radii and periods}\label{modulus}

For a stable point $p$, a choice of stability radii is a sequence of positive rational numbers $r_j$ such that
\begin{equation}\label{radius}
       \|z-p\|<r_j\quad\Longrightarrow\quad
       \|\Phi_t(z)-p\|<2^{-j}\quad(t\ge0).
\end{equation}
The choice may be far from optimal. The following results concern every choice, rather than the complexity of an extremal radius.

\begin{prop}\label{modhard}
For any computable stable equilibrium of a rational polynomial field a sequence as in \eqref{radius} can be obtained with $K$ from a name of the point. For one rational equilibrium of the field of Theorem~\ref{mainA}, every such sequence computes $K$, even if only spherical starts are tested.
\end{prop}

\begin{proof}
For the upper bound search with $K$ for a successful pair in \eqref{balltest} at precision $2^{-j}$. From strict containment of the equilibrium in the initial open ball, a positive rational radius fitting inside that ball can be computed. Stability guarantees termination at every precision.

For the lower bound enumerate the halting problem using a fixed stage convention. For each $e$ entering at stage $t_e\ge0$, place a positive height
\[
                a_e=2^{-e-1}
          \quad\text{at}\quad x_e=2^{-t_e-1}.
\]
Take $H(x)$ to be the supremum of zero and all heights placed at $x$. In particular $H(0)=0$. For any positive rational $s$ only finitely many $e$ have $a_e\ge s$. With $K$ we can determine exactly which of these enter and run those enumerations to obtain $t_e$. Thus $\{H<s\}$ is the complement of a finite list of rational points uniformly computable with $K$. This suffices for admissibility, regardless of repeated positions.

Consider the arc realizing this profile, with stable endpoint $p=E_i(0)$. For any prescribed $e$ use a precision $j$ with $2^{-j}<a_e/4$. From $r_j$ and continuity of the explicit arc find $T$ so large that
\[
  \|E_i(2^{-t-1})-p\|<\min\{r_j/2,a_e/4\}
                         \quad\text{for all }t\ge T .
\]
For example the derivative of $b_0(x)$ has norm $2/(1+x^2)$, so $2h_*$ is a Lipschitz bound for the arc. If $e$ entered at some stage $t\ge T$, then the profile at $x_e$ would give starts arbitrarily close to $E_i(x_e)$ with excursions from that point exceeding $3a_e/4$. Choose one within $r_j/2$ of it. This start is within $r_j$ of $p$ yet goes farther than $a_e/2$ from $p$, contradicting \eqref{radius}. The excursion can be taken on the sphere. It follows that checking entry through stage $T$ decides $e\in K$.
\end{proof}

\begin{cor}
No computable sequence of positive lower bounds for the stability radii at this point exists.
\end{cor}
\begin{proof}
Any such bounds would themselves be a choice of radii. For computable positive real bounds one could first compute strictly smaller positive rational bounds.
\end{proof}

The same phenomenon limits how quickly periods of nearby orbits can be controlled. Write $P(z)$ for the least positive period at a nonstationary periodic point. This exists since the stabilizer in $\R$ is a closed subgroup which is neither $\{0\}$ nor all of $\R$.

\begin{prop}\label{periodbound}
Let $L>0$ bound the Lipschitz constant of a smooth norm-preserving field on the closed unit ball. Suppose every moving orbit on the sphere is periodic. If $p$ is an equilibrium and a unit start $z$ reaches distance $b>\|z-p\|$ from $p$, then
\[
             P(z)\ge \frac{2}{L}
                   \log\frac{b}{\|z-p\|}.
\]
In particular periods are unbounded near every unstable unit equilibrium. They are also locally unbounded at the stable rational point of Proposition~\ref{modhard}.
\end{prop}

\begin{proof}
Any point of the orbit can be visited at a signed time of magnitude at most $P(z)/2$. Apply the Lipschitz growth bound in both directions from the equilibrium to get $b\le e^{LP(z)/2}\|z-p\|$. At an unstable point a fixed positive $b$ can be used along starts tending to it. At the designated stable point, if all nearby periods were bounded then some integer bound would work inside a fixed rational neighborhood. The same inequality would give computable stability radii for spherical starts by taking rational lower approximations to $2^{-j}e^{-LP_{\max}/2}$ within that neighborhood. Here $L$ can be a fixed positive integer because the field is polynomial. Existence of these constants suffices to contradict Proposition~\ref{modhard}.
\end{proof}

\section{A compact graph for full second-order arithmetic}\label{graph}

We next prove the last assertion of Theorem~\ref{mainB}. In fact the arc can be chosen to have a computable Lipschitz escape profile. Its stable subset will be compact and perfect, of Hausdorff dimension zero. Thus the complexity of the metric theory does not require an oracle in the presentation of the profile, or isolated points in its zero set.

\subsection{The language}

By full second-order arithmetic truth we mean truth in the standard two-sorted structure
\[
               (\N,\mathcal P(\N),+,\cdot,0,1,\in)
\]
with full quantification over the second sort, as opposed to quantification over a prescribed countable collection of sets. We can equally use ternary relations for the arithmetic operations, since each relation will define the graph of a total single-valued function. For the general conventions on second-order arithmetic see Simpson~\cite{Simpson}.

We first describe a graph whose vertices have types. All types will be recoverable using only adjacency. Each arithmetic component has the following types of main vertices:
\begin{itemize}
\item number vertices labeled by $\widehat\N=\N\cup\{\infty\}$,
\item set vertices labeled by all sequences in $2^\N$,
\item three distinct port types, each labeled by $\widehat\N$,
\item a membership type labeled by $\widehat\N$,
\item an addition type and a multiplication type, each labeled by pairs in $\widehat\N^2$.
\end{itemize}
The point $\infty$ is an actual vertex used in making the relation closed. We will define it intrinsically and remove it from the interpreted arithmetic.

Give $\widehat\N$ the topology of the one-point compactification of the discrete natural numbers. Use the embedding in $2^\N$ given by
\[
                n\mapsto 0^n1 0^\infty,\qquad
                \infty\mapsto 0^\infty.
\]
Extend addition by $n+\infty=\infty+n=\infty$, including $n=\infty$. Extend multiplication by
\[
          0\cdot\infty=\infty\cdot0=0,\qquad
          n\cdot\infty=\infty\cdot n=\infty
                              \quad(n\ne0).
\]
Both operations are continuous and computable on this compact space. To determine the output through a given initial string of length $k$, determine whether each input is one of the finitely many values below $k$ or belongs to the tail. For addition, either tail forces a tail output. For multiplication, test for zero separately, after which either tail forces a tail output. This works for all $k\ge1$ and gives a finite rule on prefixes.

\subsection{Incidence rules and recovery of the types}

Join number $n$ to its vertex of label $n$ at each of the three ports and at the membership type. A table vertex $(i,j)$ for an operation $\star$ is joined to port one at $i$, port two at $j$, and port three at $i\star j$. Finally set vertex $s$ is joined to membership vertex $n$ exactly when
\begin{equation}\label{member}
             n=\infty\qquad\text{or}\qquad
             (n\in\N\ \text{and}\ s(n)=1).
\end{equation}
This is closed: a failure has a finite value of $n$ and the bit at that value certifies failure. Including every incidence at $\infty$ is what keeps the relation closed as the membership index goes to infinity.

Assign to each main type a different integer $d\ge2$. Attach exactly $d$ private leaves to each vertex of this type. For each separate leaf number use a new type with the same compact label space as the parent. Incidence is by equality of the label. There are no edges except those given above and their reversals. No edge joins vertices of the same type. This last property will let us take midpoints of pairs from distinct compact spaces without a diagonal ambiguity.

\begin{lem}\label{decodegraph}
In the undirected graph of one component, adjacency alone defines the standard two-sorted arithmetic structure without parameters.
\end{lem}

\begin{proof}
A leaf is a vertex of degree one. Every main vertex has at least two incident leaves. For fixed $d$ a first-order formula expresses that exactly $d$ distinct neighbors have degree one, by exhibiting them and quantifying over all other neighbors. These formulas identify the main types. In particular no leaf is mistaken for a main vertex.

The unique membership vertex adjacent to every set vertex is the one labeled $\infty$, since the all-zero sequence misses every finite label. The corresponding unique number neighbor is the number $\infty$. Exclude this one number. For remaining numbers the port neighbors are uniquely determined. A table vertex incident with the prescribed port neighbors of $i,j,k$ defines the relation $i\star j=k$ for the specified operation. The rows using an infinite input cannot pass both finite port tests. For membership, take the membership neighbor of the number and ask whether it is adjacent to the set vertex. This gives exactly the corresponding bit. All subsets occur, each once. The additive identity and the multiplicative identity are definable from the recovered graph relations of the operations.
\end{proof}

\subsection{Making the space perfect}

Take a disjoint union of copies of the component, indexed by another sequence $r\in 2^\N$. Include this coordinate in every vertex address, and require its equality in every incidence. Thus each type now has a compact label space with no isolated points. The same is true for the closed set of edges of any nonempty type pair, since $r$ can be varied simultaneously in both endpoints.

All points in one copy are within a fixed finite graph distance of each other. For precision, every set is adjacent to the membership vertex $\infty$. Every number is within three steps of that vertex by going through its membership neighbor and the set of all ones. Every port is adjacent to its number. Every table vertex is adjacent to a port. Every membership vertex is within two steps by the set of all ones. Leaves cost one further step. Thus distance at most twelve defines being in the same component.

The test that an arithmetic sentence holds in one component is now first-order in the full graph. Choose any vertex existentially and relativize the interpretation to its component using this fixed distance test. All components are isomorphic. No designation of a particular binary sequence is needed in a sentence.

\subsection{Effective compactness}

We will need both negative information, in the form of finite open covers, and positive information, in the form of approximating finite nets. For the spaces here one can use finite products of binary sequence spaces and a finite discrete type index. For each depth $k$ there are only finitely many cylinders specified by the first $k$ bits in each factor. A finite union of such cylinders covering the whole space can be recognized at a common depth. Diameters tend effectively to zero, for example in the metric with distance $2^{-j}$ at first difference $j$.

\begin{lem}\label{graphcompact}
The full vertex space and the space of unordered edges represented in a fixed order of distinct endpoint types are computably compact. They admit effective finite nets of arbitrarily fine mesh.
\end{lem}

\begin{proof}
The compact spaces $\widehat\N$ and $2^\N$ have decidable prefix extension and computable representatives in every nonempty cylinder. So do their finite products. The vertex spaces are finite unions of such products. A number--port or number--membership incidence is given by equal labels, and the leaf incidences copy parent addresses. The table incidences are continuous images of the compact table label spaces by the computable prefix rules for the operations. All these statements include equality of the component coordinate.

For \eqref{member}, a prefix of the number label specifying a finite $n$ permits extension precisely when the prefix of the set does not already force bit $n$ to zero. One can complete the set by supplying that bit if necessary. A prefix that has not specified any finite $n$ admits the choice $\infty$ with any set. These finite tests give both a decision on prefix extension and computable representatives. The component coordinate can be copied on the two endpoints once its prescribed prefixes agree.

For a computable continuous image in the above finite constructions, a finite cover of the image can be verified by pulling it back and searching for a finite cylinder subcover of the compact source. Finite nets follow by using the finite prefix rules or a computable modulus on the compact source. In particular for a table output, sufficiently long common prefixes give arbitrarily many common output bits by the explicit arithmetic rules. A finite union of these compact pieces proves the assertions.
\end{proof}

\section{Recovering the graph from distances}\label{midpoints}

We embed the graph in a short interval of angles. Each vertex will be an angle and each edge will supply the arithmetic mean of its endpoint angles. We must control all other possible means, including those involving edge points themselves. In particular an ordinary Cantor embedding with many rational relations among its values would not suffice.

\subsection{An independent family of angles}

Encode the type of each vertex by a distinct finite binary word of one common length. Within a type, interleave the bits of the finite list of its sequence coordinates. This embeds the vertex address space into $2^\N$ computably and injectively. The image is compact. It is harmless to define the following angular map on all of $2^\N$.

\begin{lem}\label{independent}
There exists a computable injection $\theta:2^\N\to(0,1)$ such that every finite tuple of distinct image values is linearly independent over $\Q$. For $j\ge1$ all images in any cylinder of length $j$ lie in an explicitly given rational closed interval of length at most $2^{-j^2}$.
\end{lem}

\begin{proof}
Start with a closed rational interval of positive length inside $(0,1)$. At stage $j$ choose two disjoint closed child intervals of positive length strictly inside each current interval. Use the specified length bound. In addition, writing $I_s$ for the resulting intervals with $|s|=j$, require
\[
      \sum_{|s|=j} a_s t_s\ne0
                 \quad\text{for all } t_s\in I_s
\]
for every integer vector with $\max_s |a_s|\le j$ except the zero vector.

To see that the stage is possible, first choose one center for each child inside the designated parent, with the two centers in prescribed strict order. The available open set in the product is nonempty. The forbidden equalities form finitely many proper hyperplanes. Their union cannot contain an open box, for example because the product of their defining nonzero linear polynomials is a nonzero polynomial. Choose rational centers outside that union and shrink rational intervals around them. Each constraint can be checked by the extrema of a rational linear form over a box. Thus an enumeration of finite rational choices terminates.

A binary sequence determines a single limiting point, with the length bound giving effective approximation. Distinct sequences separate at finite depth. Given a purported rational dependence, clear denominators and take a level separating its distinct addresses and at least as large as all absolute coefficients. The remaining coefficients at that level can be taken zero. The imposed inequalities contradict the dependence.
\end{proof}

For the set of vertices $\mathcal V$ and edges $\mathcal E$ define
\begin{equation}\label{angset}
  S=\{\theta(v):v\in\mathcal V\}
       \ \cup\
    \left\{\frac{\theta(v)+\theta(w)}2:
                            \{v,w\}\in\mathcal E\right\}.
\end{equation}
Here $\theta(v)$ includes the address encoding. The single and pair representations are unique and have disjoint images, since an equality between two different formal expressions would contradict Lemma~\ref{independent}.

\begin{prop}\label{thinset}
The angle set $S$ is a nonempty computably compact perfect set of Hausdorff dimension zero. Distance from an input real number to $S$ is a computable function.
\end{prop}

\begin{proof}
Lemma~\ref{graphcompact} and the cylinder bounds of Lemma~\ref{independent} supply finite nets of any prescribed mesh for the vertex and edge images. For example to approximate the mean of a pair one needs only the two endpoint approximations of the requested precision. The compactness of both pieces follows from continuity. Varying the common component coordinate at increasingly late bits produces distinct nearby points for both vertices and edges, so there are no isolated points.

At level $j$ the union of the vertex intervals and all half sums of two such intervals has at most $2^j+2^{2j}$ intervals of length at most $2^{-j^2}$. For every $s>0$ their total $s$-power of diameters tends to zero. These covers prove the dimension assertion. Finally the minimum distance to a finite $\eps$-net approximates distance to the compact set within $\eps$, with an additional error at most the precision used to approximate the net points. This is uniform in the input.
\end{proof}

\subsection{No unintended centers}

\begin{lem}\label{means}
If $\alpha,\beta,\gamma$ are pairwise distinct elements of $S$ and $2\beta=\alpha+\gamma$, then $\alpha$ and $\gamma$ are vertex angles joined by an edge, and $\beta$ is its edge angle. Conversely every edge gives such a triple.
\end{lem}

\begin{proof}
In the vector space with formal basis $e_v$ indexed by vertices, use the vectors $e_v$ and $(e_v+e_w)/2$ associated to the points of \eqref{angset}. Rational linear independence makes the numerical equation an equation among these vectors. All coefficients are nonnegative and sum to one. A basis vector cannot be a proper midpoint because its support contains only one index. If the center is supported on $v,w$, the two endpoint vectors can use only those indices. Among the three possible vectors on those indices only $e_v,e_w$ are distinct from the center. Both must occur. The converse follows from the definition of the edge angle.
\end{proof}

In the relation $2\beta=\alpha+\gamma$ with the center distinguished by its argument position, the vertices are now definable as points never serving as centers of pairwise distinct triples. Two distinct such vertices are adjacent exactly when they have a center in the domain. Both are parameter-free first-order definitions.

\subsection{The stable domain}

The angle of $b_0(x)$ from the second axis, measured towards the first, is
\[
                        \psi(x)=2\arctan x .
\]
It increases from zero to $\pi/2$, which contains $(0,1)$ in its interior. Define on $[0,1]$
\[
              H_{\rm geom}(x)=\tfrac12\dist(\psi(x),S).
\]
This function is computable, has values in $[0,1]$ and is Lipschitz with constant at most one. In particular it is admissible. Choose a test arc with this exact profile. Its stable parameters are exactly $\psi^{-1}(S)$. The inverse angle map on the indicated interval and the arc map have bounded derivatives, and the chord metric is comparable there to angular distance. Thus the stable domain is again compact, perfect and of Hausdorff dimension zero.

Along this arc the homogeneous chord between two parameters equals
\begin{equation}\label{chord}
                   2h_*\sin\left(\frac{|\psi(x)-\psi(y)|}{2}\right).
\end{equation}
This is strictly increasing in the absolute angular separation on the entire range. For three distinct domain points, equality of the two distances with a common second argument is therefore exactly the mean relation of Lemma~\ref{means}. We have reconstructed the graph of Section~\ref{graph} by first-order formulas in the ternary predicate alone.

\begin{proof}[Proof of Theorem~\ref{mainB}]
The stable set characterization and the decision assertions follow from Propositions~\ref{stableg}, \ref{pointtest}, \ref{realtest} and \ref{modhard}. For the theory lower bound, translate a sentence of second-order arithmetic into a first-order sentence about the graph by choosing a component and using the interpretation of Lemma~\ref{decodegraph}. Replace the vertex and adjacency predicates by the distance formulas just proved. All steps are effective syntactic translations.

For the reverse reduction use sets of integers to code fast rational Cauchy names for parameters. Validity, equality of named reals, membership in $[0,1]$ and vanishing of the computable function $H_{\rm geom}$ are arithmetical on such codes. Equality of two distances is arithmetical as well, by comparing their approximations to every precision. Replace each first-order quantifier by a set quantifier restricted to valid names of domain elements. All atomic replacements are independent of the chosen name and every domain element has a name. This gives a computable truth-preserving translation in the other direction.
\end{proof}

\section{Quadratic embeddings and changes of metric}\label{quadsetup}

The rest of the paper proves Theorem~\ref{mainC}. The input is now the single homogeneous field $F$ from Section~\ref{system}. The task has two parts. First we need embeddings defined by rational formulas and a degree reduction compatible with the conservation laws. Second we must track actual chord lengths. A topological conjugacy suffices for stability on its image but does not by itself preserve an exact escape function.

\subsection{Skew matrices and tensor powers}

Let $V=\R^n$ be the Euclidean space of the original homogeneous coordinates, so $\Sph(V)$ is its unit sphere. Write $N$ for the degree of $F$ and put $m=N-1\ge3$. Since $x\cdot F(x)=0$, differentiating in the ambient space gives
\[
    DF(x)^\top x=-F(x).
\]
Euler's homogeneous identity gives $DF(x)x=N F(x)$. Thus
\begin{equation}\label{skew}
       A(x)=\frac{DF(x)-DF(x)^\top}{N+1}
       \qquad\text{satisfies}\qquad A(x)x=F(x)
\end{equation}
for all $x$. The entries of $A$ are homogeneous of degree $m$ and rational.

Give $V_j=V^{\otimes j}$ the Euclidean tensor product metric. The permutation of any set of factors is orthogonal. Write $S_j$ for the orthogonal projection onto the subspace of symmetric tensors, given by averaging over all permutations. For any skew matrix $B$ on $V$ define
\[
     B^{[j]}=\sum_{a=1}^j
      I^{\otimes(a-1)}\otimes B\otimes I^{\otimes(j-a)} .
\]
This is skew and commutes with $S_j$. Moreover
\begin{equation}\label{tensorlaw}
       B^{[j]}x^{\otimes j}
       =\left.\frac{\mathrm d}{\mathrm dt}
                   (x+t Bx)^{\otimes j}\right|_{t=0}.
\end{equation}
A linear map $\mathcal A:V_m\to\mathfrak{so}(V)$ with
\[
                \mathcal A(x^{\otimes m})=A(x),
                   \qquad \mathcal A S_m=\mathcal A
\]
is obtained by lifting each degree-$m$ monomial to the corresponding coordinate and then composing with $S_m$. Lift upper triangular entries and impose skew symmetry. The map is rational. Its action on symmetric tensors is determined by the diagonal powers, which span that subspace. For instance the coefficients of $(\sum_i t_i e_i)^{\otimes m}$ as a polynomial in the $t_i$ span the symmetric tensors, so a functional vanishing on all pure powers annihilates the subspace.

\subsection{The chord change}

Take nonnegative rational weights $\lambda_j$ for finitely many orders $j\ge1$, with $\lambda_1>0$, and an additional constant vector $b$. Suppose
\[
                  \|b\|^2+\sum_j\lambda_j^2=1.
\]
Consider the injection of the unit sphere
\begin{equation}\label{embed}
            \mathcal I(x)=(b,(\lambda_j x^{\otimes j})_j).
\end{equation}
Its inverse on the image is given by the order-one projection divided by $\lambda_1$. For unit inputs $x,y$, $(x^{\otimes j})\cdot(y^{\otimes j})=(x\cdot y)^j$. Hence the output chord depends only on the input chord $d_0=\|x-y\|$ and is
\begin{equation}\label{omega}
     \chi(d_0)=
       \left(2\sum_j\lambda_j^2
              \big[1-(1-d_0^2/2)^j\big]\right)^{1/2}.
\end{equation}

\begin{lem}\label{metric}
If
\begin{equation}\label{smallweights}
                  \sum_{j\ge2}j\lambda_j^2<\lambda_1^2,
\end{equation}
then $\chi$ is strictly increasing on $[0,2]$. It is computable for computable weights. Whenever $\chi(B_*)>1$, the set of profiles realized by the embedded periodic orbits relative to the image sphere contains every admissible profile, provided their time parametrization changes by a positive constant.
\end{lem}

\begin{proof}
With $t=1-d_0^2/2$, the polynomial $\sum_j\lambda_j^2 t^j$ has derivative at least $\lambda_1^2-\sum_{j\ge2}j\lambda_j^2$ for $-1\le t\le1$. This proves strict increase of \eqref{omega} as a function of chord length. Computability follows by the displayed formula, using the nonnegative square root.

A sequence of starts in the image tends to the embedded point exactly when its preimages tend to the original point. Because the time change is positive, every finite segment corresponds to a finite segment. Thus the untruncated profile relative to the image is $\chi$ applied to the original untruncated profile by continuity and monotonicity. For a desired admissible $H$ use the open set
\begin{equation}\label{newcode}
             O_i=\{(x,t):\chi(B_*L(t))>H(x)\}.
\end{equation}
It is uniformly effectively open relative to $K$ by the inverse image argument of Section~\ref{upper} and extension above height one. It is the complement of the hypograph of a function into $[0,1]$ because the left side inside the comparison increases continuously from zero to a value above one. The proof of Sections~\ref{detune} and \ref{attain} realizes, before embedding, exactly the untruncated height whose image under $\chi$ is $H(x)$. This proves the claim without ever evaluating $H$ at an input point.
\end{proof}

The same strict increase preserves equality of chords from a common point, so the ternary relation of Theorem~\ref{mainB} is unchanged on an embedded arc. A Lipschitz bound for the embedding follows, for example, from the telescoping expansion of the difference of two tensor powers,
\[
         \|x^{\otimes j}-y^{\otimes j}\|\le j\|x-y\|
                         \qquad(\|x\|=\|y\|=1).
\]
This gives the effective bound on the approach to the endpoint needed in Proposition~\ref{modhard}.

\section{A divergence-free quadratic realization on an invariant sphere}\label{relative}

A polynomial sphere field can be represented by a finite-dimensional quadratic system by lifting its coordinate functions. In the present setting the derivative representation \eqref{skew} keeps all coefficients rational. We will keep only the first and highest orders. The verification of divergence must include nonsymmetric tensors, since it is an assertion on the entire ambient quadratic space.

\subsection{The field}

Choose positive rational $a,b$ with $a^2+b^2=1$,
\[
                    mb^2<a^2,\qquad aB_*>1 .
\]
One can take $a=(1-t^2)/(1+t^2)$ and $b=2t/(1+t^2)$ for a sufficiently small rational $t>0$. On $V\oplus V_m$ with variables $X,Z$ put
\begin{equation}\label{liftrel}
         \dot X=B(Z)X,\qquad
         \dot Z=B(Z)^{[m]} Z,\qquad
         B(Z)=\mathcal A(Z)/b .
\end{equation}
This is homogeneous quadratic and preserves the two block norms separately. It has a rationally parametrized invariant sphere
\begin{equation}\label{Irel}
             \mathcal I_{\rm rel}(x)=(a x,bx^{\otimes m}),
                   \qquad \|x\|=1 .
\end{equation}
Indeed \eqref{skew} and \eqref{tensorlaw} show that on the image its dynamics is exactly that of $F$. The word sphere here refers to the image of a sphere under a smooth embedding. It lies on the ambient unit sphere but need not be a round subsphere.

\begin{prop}\label{divrel}
The field \eqref{liftrel} has zero ambient divergence.
\end{prop}

\begin{proof}
The $X$ block has zero divergence since $B(Z)$ is skew. Write $B(Z)=\sum_\nu b_\nu(Z)R_\nu$ for fixed skew matrices $R_\nu$ and linear functionals $b_\nu$ satisfying $b_\nu S_m=b_\nu$. In the $Z$ block the terms in which the derivative hits the last $Z$ have zero trace by skew symmetry. The remaining divergence is the linear functional
\[
                     \mathcal D(Z)=
                       \sum_\nu b_\nu(R_\nu^{[m]} Z).
\]
Since $R_\nu^{[m]}$ commutes with $S_m$, $\mathcal D(Z)=\mathcal D(S_m Z)$. It suffices to test $Z=x^{\otimes m}$ for arbitrary $x\in V$.

Put $a_\nu(x)=b_\nu(x^{\otimes m})$. The tensor identity \eqref{tensorlaw} gives
\begin{align*}
 \mathcal D(x^{\otimes m})
   &=\sum_\nu Da_\nu(x)[R_\nu x]\\
   &=\Div_x\left(\sum_\nu a_\nu(x)R_\nu x\right)\\
   &= b^{-1}\Div F(x)=0 .
\end{align*}
The second equality uses $\tr R_\nu=0$, and the third uses the identity \eqref{skew} on the whole space. The spanning statement of Section~\ref{quadsetup} completes the proof.
\end{proof}

\subsection{Scope of the relative conclusions}

The weights of \eqref{Irel} satisfy \eqref{smallweights} and $\chi(B_*)\ge aB_*>1$. Thus Lemma~\ref{metric} applies. Clear denominators in \eqref{liftrel} by a common positive integer. This changes only the time scale. The invariant image is compact, contains the rationally parametrized unit arcs, and every moving orbit on it is periodic. The quadratic field is complete even outside the image by norm conservation.

For the rational point upper bound relative to the image one can first test whether a rational vector belongs to \eqref{Irel} by projecting to $x=X/a$, checking unit norm and the tensor identities, then test whether the field vanishes there. These are rational computations. In Lemma~\ref{test} use the image of a computable dense list on the original sphere as the list of starts. Relative openness and continuous dependence give the finite strict witness. The co-enumerability test and hence the point and modulus upper bounds remain valid. Likewise the arithmetical condition on real names used in Proposition~\ref{realtest} holds for the embedded arcs.

All lower bounds of Theorem~\ref{mainB} now follow for relative perturbations. Formula \eqref{newcode} supplies the exact profiles. The inverse coordinate projection recovers the rational parameter. The explicit bound for tensor differences after Lemma~\ref{metric} supplies a computable endpoint modulus. Finally \eqref{omega} preserves all the equidistance predicates on a given arc, so the proof in Section~\ref{midpoints} gives the same interpretation. This proves the second assertion of Theorem~\ref{mainC}.

It would be incorrect to infer ambient stability from this invariant embedding alone. Nearby points may fail the relations among their tensor coordinates. We next give a different system in which such errors decay, with a correction term in the first-order component chosen to retain exact conservation of the Euclidean norm.

\section{A norm-preserving quadratic field with ambient control}\label{ambient}

We first use auxiliary coordinates in which the norm to be conserved has a small positive weight on each large tensor block. The final field will be in Euclidean coordinates. This change must be rational and the normalization of the invariant sphere must also be rational. Both requirements enter the choice of the weights.

\subsection{Parameters and equations}

Use the same $A$ and $\mathcal A$ as in \eqref{skew}, with degree $m$. Choose $q\ge m$ such that $k=q-1$ is a positive square. Write $k=s_0^2$. Include all orders $2,\ldots,q$. Let $x\in V$, $Y_j\in V_j$ for $2\le j\le q$, and write $Y_1=x$. Use additional scalar coordinates $h,z$. These are new ambient variables, separate from all coordinates in the original space $V$.

Define a vector $C_j$ by the contraction
\begin{equation}\label{contraction}
 \langle u,C_j\rangle
     =\langle u\otimes Y_{j-1},Y_j\rangle
                        \qquad(u\in V).
\end{equation}
For small positive rational parameters $\eps,\gamma$ let $B=\gamma\mathcal A(Y_m)$ and use the equations
\begin{equation}\label{amb}
\begin{aligned}
 \dot x&=Bx-zx+\eps^2\left(khx-\sum_{j=2}^q C_j\right),\\
 \dot Y_j&=B^{[j]}Y_j+x\otimes Y_{j-1}-hY_j,\qquad 2\le j\le q,\\
 \dot h&=zh+z^2+\eps^2\left(\sum_{j=2}^q\|Y_j\|^2-k\|x\|^2\right),\\
 \dot z&=\|x\|^2-h^2-hz.
\end{aligned}
\end{equation}
The system is homogeneous quadratic. The top-order coefficient $B$ is a single linear function of an independent tensor variable, even though on the desired invariant copy it is of degree $m$ as a function of $x$.

\begin{lem}\label{energy}
The quantity
\[
          \mathcal H=h^2+z^2+\|x\|^2+
                         \eps^2\sum_{j=2}^q\|Y_j\|^2
\]
is conserved. The graph
\begin{equation}\label{graphcopy}
 \mathcal M=\{h=1,\ z=0,\ \|x\|=1,\ 
                 Y_j=x^{\otimes j}\ (2\le j\le q)\}
\end{equation}
is invariant, carrying the original dynamics at speed $\gamma$.
\end{lem}

\begin{proof}
In $\dot{\mathcal H}/2$ all skew terms vanish. For each $j$ the contribution $-\eps^2\langle x,C_j\rangle$ cancels the forcing $\eps^2\langle Y_j,x\otimes Y_{j-1}\rangle$ by \eqref{contraction}. The remaining terms are
\begin{align*}
 &-z\|x\|^2+\eps^2kh\|x\|^2
             -\eps^2 h\sum_j\|Y_j\|^2\\
 &\quad+zh^2+hz^2+
    \eps^2 h\left(\sum_j\|Y_j\|^2-k\|x\|^2\right)
           +z\|x\|^2-zh^2-hz^2=0.
\end{align*}
On \eqref{graphcopy} all tensor norms are one and \eqref{contraction} gives $C_j=x$. Both scalar derivatives vanish, the correction in $\dot x$ vanishes, and $x\otimes Y_{j-1}=Y_j$. The remaining skew terms are precisely the derivatives of the tensor powers when $\dot x=\gamma F(x)$.
\end{proof}

For fixed positive $\eps$, pass to Euclidean coordinates by using $\eps Y_j$ in every tensor block of order at least two. The Euclidean norm squared is then $\mathcal H$. The copies of $\mathcal M$ at all positive scales are invariant by \eqref{scaling}. On the sphere containing $\mathcal M$ the squared norm is $2+k\eps^2$. For the estimates it is preferable to work on this sphere before normalizing to unit norm.

\subsection{Coordinates normal to the graph}

Put $S_\eps=\{\mathcal H=2+k\eps^2\}$. In a neighborhood of $\mathcal M$ on $S_\eps$ use coordinates
\begin{equation}\label{normal}
      v=x/\|x\|,\qquad l=\|x\|-1,\qquad
      D_j=Y_j-v^{\otimes j},\qquad
      w=(l,z,D_2,\ldots,D_q).
\end{equation}
Here $v$ lies on $\Sph(V)$ and $w$ belongs to a fixed Euclidean vector space. Recover $x=(1+l)v$, $Y_j=D_j+v^{\otimes j}$ and
\begin{equation}\label{solve}
       h=\left(2+k\eps^2-z^2-(1+l)^2-
              \eps^2\sum_j\|D_j+v^{\otimes j}\|^2\right)^{1/2}.
\end{equation}
The positive root is smooth on a common neighborhood of $w=0$ for small $\eps$, including at $\eps=0$. This is an important reason for using the unscaled $Y_j$ during the proof. At zero weight the global level set need no longer be compact, but these local charts and the differential equations in them have a smooth limit. All uniform estimates below use compactness only of the original sphere times a fixed small closed ball in these coordinates.

\begin{lem}\label{normalmatrix}
At $\eps=\gamma=0$ the normal variational system along $w=0$ is $\dot w=M(v)w$ where $M(v)$ is block lower triangular with initial block
\[
                          \begin{pmatrix}0&-1\\4&-1\end{pmatrix}
\]
and remaining diagonal blocks $-I$. The tangential velocity is zero at these parameter values throughout the coordinate neighborhood.
\end{lem}

\begin{proof}
At zero parameters, $\dot x=-zx$ gives $\dot v=0$ and $\dot l=-z(1+l)$. By \eqref{solve} the differential in the normal variables at $w=0$ gives $\mathrm dh=-\mathrm dl$. The linear part of $\dot z=(1+l)^2-h^2-hz$ is therefore $4l-z$. In $\dot D_j$ the derivative of $v^{\otimes j}$ vanishes and the term $x\otimes Y_{j-1}$ depends only on $l,v$ and earlier blocks. The derivative of $h$ involves only $l$. The remaining dependence on $D_j$ is $-D_j$ in the linearization. All constant terms vanish by invariance.
\end{proof}

\subsection{Uniform exponential decay}

We give the estimates in the charts \eqref{normal}. All vector norms and operator norms in this subsection use fixed Euclidean structures on the unscaled coordinates. Constants can depend on the chosen first field $F$ and on $q$, but are uniform in a sufficiently small rectangle of parameters $\eps,\gamma$.

\begin{prop}\label{decay}
There are constants $C,\lambda,r_0>0$ such that, for all sufficiently small nonnegative parameters, every solution on $S_\eps$ in the positive chart with $\|w(0)\|<r_0$ remains in the chart and satisfies
\[
                     \|w(t)\|\le C e^{-\lambda t}\|w(0)\|
                                      \qquad(t\ge0).
\]
\end{prop}

\begin{proof}
The initial block of $M(v)$ has characteristic polynomial $\lambda^2+\lambda+4$. All eigenvalues of $M(v)$ therefore have strictly negative real part by Lemma~\ref{normalmatrix}. For each $v$ define
\[
        P(v)=\int_0^\infty
                  \exp(sM(v)^\top)\exp(sM(v))\dd s .
\]
The integral converges by the exponential estimate from Jordan form, and $P(v)$ is positive definite because the integrand at $s=0$ is $I$. Differentiating the integrand in $s$ gives
\begin{equation}\label{lyap}
               M(v)^\top P(v)+P(v)M(v)=-I .
\end{equation}
To see that $L\mapsto M^\top L+LM$ is invertible, take $L$ in its kernel. Then $\exp(sM^\top)L\exp(sM)$ is constant in $s$ and tends to zero. Thus $L=0$. Consequently $P$ is smooth by inversion of a finite matrix with smooth entries. Compactness supplies positive constants $a_0,b_0$ and a finite bound $b_1$ such that
\[
      a_0 I\le P(v)\le b_0 I,\qquad \|DP(v)\|\le b_1.
\]

Write the chart equations as $\dot v=T(v,w)$ and $\dot w=W(v,w)$, suppressing the two parameters. By Lemma~\ref{energy}, $W(v,0)=0$ identically for all parameters. Given any $\alpha>0$, shrink the coordinate neighborhood and parameter rectangle so that
\[
     \|W(v,w)-M(v)w\|\le\alpha\|w\|,\qquad
     \|T(v,w)\|\le\alpha .
\]
The first estimate follows by integrating the normal derivative in $w$ from zero and using continuity at $\eps=\gamma=0,w=0$. The second follows from vanishing of the limiting tangential velocity. Both are uniform in $v$.

Set $V_0=w^\top P(v)w$. By \eqref{lyap},
\[
  \dot V_0
      \le\big(-1+2b_0\alpha+b_1\alpha\big)\|w\|^2
      \le-\tfrac12\|w\|^2
\]
once $\alpha$ is small. If the estimates hold for $\|w\|\le r$, take $r_0<r\sqrt{a_0/b_0}$. A solution starting in this smaller ball cannot reach the outer boundary because $V_0$ would have to rise. Compactness of the chart closure gives continuation. Finally
\[
       V_0(t)\le V_0(0)e^{-t/(2b_0)}
\]
gives the claim with $C=\sqrt{b_0/a_0}$ and $\lambda=1/(4b_0)$.
\end{proof}

\section{Exact control of ambient escape}\label{shadow}

Exponential decay of distance to an invariant set alone does not give the required comparison of trajectories near equilibria. An error accumulated before reaching that set can change the later location on it. We compare the entire projected trajectory to one exact sphere orbit with a nearby initial point.

\subsection{An orbit comparison}

Let $\phi_t$ be the flow of $\gamma F$ on $\Sph(V)$. It exists for positive and negative times. Let $L_0$ bound the ambient derivative of $F$ on the sphere, increased to be positive. The variational equation gives
\begin{equation}\label{variation}
                  \|D\phi_t\|\le e^{J|t|},
                        \qquad J=\gamma L_0 ,
\end{equation}
on tangent vectors measured in the ambient norm. We may take $\gamma$ small enough that $J<\lambda/2$ with $\lambda$ from Proposition~\ref{decay}. In the chart, $T(v,0)=\gamma F(v)$. Its smooth dependence on $w$ therefore implies
\[
            \|\dot v-\gamma F(v)\|\le C_1\|w\|
\]
throughout a sufficiently small uniform chart as above.

\begin{prop}\label{tracking}
For every trajectory covered by Proposition~\ref{decay} there is a point $v_*$ of $\Sph(V)$ with
\begin{equation}\label{shadowbound}
       \|v(t)-\phi_t(v_*)\|\le
                C_2 e^{-\lambda t}\|w(0)\|
                             \qquad(t\ge0).
\end{equation}
In the Euclidean coordinates of Lemma~\ref{energy}, the full trajectory is within $C_3 e^{-\lambda t}\|w(0)\|$ of the corresponding trajectory on $\mathcal M$.
\end{prop}

\begin{proof}
Fix $t\ge0$ and consider the curve $\phi_{t-s}(v(s))$ for $s\ge t$. Differentiation with respect to $s$ gives
\[
 \frac{\mathrm d}{\mathrm ds}\phi_{t-s}(v(s))=
        D\phi_{t-s}(v(s))
             \big[\dot v(s)-\gamma F(v(s))\big]
\]
by the flow identity for its generating vector field. Using \eqref{variation} and Proposition~\ref{decay}, its speed is at most
\[
             C C_1 e^{J(s-t)-\lambda s}\|w(0)\|.
\]
This has integral at most $C C_1 e^{-\lambda t}\|w(0)\|/(\lambda-J)$ on $[t,\infty)$. Hence the curve converges on the sphere and its limit differs from $v(t)$ by at most that bound.

At $t=0$ call the limit $v_*$. For an arbitrary fixed $t$ it equals $\phi_t(v_*)$ by the flow law and continuity. This proves \eqref{shadowbound}, including closeness at the initial time. For the last assertion use the chart reconstruction \eqref{solve}, the bound on $w$ and the Lipschitz estimates for tensor powers. Smooth functions on this compact chart have bounded derivatives, and chord and intrinsic distance on the original sphere are uniformly comparable. Passing to $\eps Y_j$ multiplies the corresponding errors by the fixed factor $\eps$.
\end{proof}

\subsection{The profile on the entire energy sphere}

Let $\mathcal J(x)$ be the point of $\mathcal M$ associated with $x\in\Sph(V)$, in Euclidean coordinates. Write $r_*=\sqrt{2+k\eps^2}$, the common radius. The embedding on the unit sphere is $\mathcal I_{\rm amb}(x)=\mathcal J(x)/r_*$.

\begin{prop}\label{transfer}
For every equilibrium $x_0$ on the original sphere the untruncated escape measured at $\mathcal J(x_0)$ on the entire radius-$r_*$ sphere equals the escape there measured using only starts on $\mathcal M$. At $\mathcal I_{\rm amb}(x_0)$ both unit-spherical and ambient untruncated escapes are this same value divided by $r_*$.
\end{prop}

\begin{proof}
The inequality from the subset to the entire sphere is immediate. For the other direction let $z_i\to\mathcal J(x_0)$ on the indicated energy sphere and choose any nonnegative times $t_i$. Since $\eps>0$ is now fixed, convergence in Euclidean coordinates implies convergence in the chart, and $w_i(0)\to0$. The chart applies for all large $i$. By Proposition~\ref{tracking}, the corresponding exact initial points $v_{*,i}$ converge to $x_0$. The two endpoints at time $t_i$, one from $z_i$ and one from $\mathcal J(v_{*,i})$, differ by at most $C_3\|w_i(0)\|$. Every limiting displacement is thus reproduced by starts on $\mathcal M$. No upper bound on the sequence $t_i$ was required.

The second assertion follows from homogeneity by \eqref{scaling}, first between the two spheres and then from the unit sphere to ambient starts as in Section~\ref{upper}.
\end{proof}

\subsection{Rational choices and the full height range}

We now make the positive parameters fixed rationals. The normal estimates allow every sufficiently small positive $\eps$ and $\gamma$, with $\gamma$ also subject to \eqref{variation}. To see explicitly that the common radius may be rational, recall that $k=s_0^2$. Choose a rational $p>\sqrt2$ close to $\sqrt2$, and set
\[
        r_*=\tfrac12(p+2/p),\qquad
        \eps=\frac{p-2/p}{2s_0}.
\]
Then $r_*^2-k\eps^2=2$ and $\eps\to0$ as $p\downarrow\sqrt2$. Take $p$ close enough that in addition
\begin{equation}\label{weightamb}
          \eps^2\sum_{j=2}^q j<1,\qquad r_*<B_* .
\end{equation}
The strict inequality $B_*>\sqrt2$ made this possible.

The scaled embedding is of form \eqref{embed}, with the two constant coordinates $(1/r_*,0)$, weight $\lambda_1=1/r_*$ and all other weights $\lambda_j=\eps/r_*$ for $2\le j\le q$. Its chord function satisfies \eqref{smallweights} by \eqref{weightamb} and
\[
                     \chi(B_*)\ge B_*/r_*>1 .
\]
The embedded points are rational at rational parameters. Conversely $x$ is recovered by projecting onto the first-order block and multiplying by $r_*$. Every coefficient of the transformed field in the Euclidean coordinates is rational because $\eps$ is rational and nonzero. Clear denominators by a common positive integer.

The existence of fixed rational choices is enough for the statements about one field, since the reductions use constants independent of the index. They can also be selected using strict polynomial inequalities. For example $P(v)$ of \eqref{lyap} is obtained by linear inversion of the polynomial matrix in the normal equation at zero parameters. Its entries are rational functions on the unit sphere with nonvanishing denominators there. Positive bounds for $P$ and upper bounds for its derivative can be searched for by real closed field quantifier elimination~\cite{BPR}. The inequalities for the chart in Proposition~\ref{decay} can likewise be checked on closed tubes with \eqref{solve} represented by a positive square root variable bounded away from zero. These are finite-dimensional polynomial inequalities. The existence proof shows that sufficiently small rational tubes and parameter rectangles pass the tests. This observation is solely about choosing constants. No precision-dependent stability test for the final field follows from it.

\begin{proof}[Completion of Theorem~\ref{mainC}]
On the embedded copy the flow is carried from the original field by a constant positive speed change. Lemma~\ref{metric} and \eqref{newcode} give every admissible profile on it. Proposition~\ref{transfer} proves the same statement for full spherical and ambient perturbations. All these quantities agree before truncation on the arcs selected for heights in $[0,1]$.

For arbitrary inputs the upper-bound tests in Section~\ref{upper} apply to the final rational polynomial fields and rationally parametrized arcs. The lower bounds use the realized profiles, the rational endpoint and the computable modulus of the arc map. Equidistance on the original arc is preserved by \eqref{omega}. Thus the interpretations and reductions in Theorem~\ref{mainB} work for the ambient construction. The relative construction was proved in Section~\ref{relative}.
\end{proof}

\section{Fibers of the closed orbit relation}\label{fibers}

The circle rotations behind the proof yield more than a bound on the largest escape. We record the exact sets of possible endpoints. This gives a version of the construction for closed relations whose vertical sections need not be intervals.

For a flow on the unit sphere put
\[
    \mathcal R=\{(z,\Phi_t(z)):z\in\Sph(V),\ t\ge0\},
        \qquad
    \mathcal C(p)=\{y:(p,y)\in\overline{\mathcal R}\}.
\]
The fiber $\mathcal C(p)$ is taken in the closure of the relation before fixing its first argument. Taking the closure of the individual orbit of an equilibrium would give only that equilibrium. Here $\mathcal C(p)$ includes the limits of endpoints obtained by perturbing the start as in \eqref{profile}. In particular its radius around $p$ equals the untruncated escape. For a pointwise periodic flow the forward relation already contains the entire orbit in both directions, so $\mathcal R$ is an equivalence relation. We do not assume transitivity of its closure.

For $t\in[0,1]$ write $\mathcal P(p,t)$ for the circle obtained by leaving all the coordinates of a test point $p$ fixed except for its block $Y$, and rotating this block about the axis
\[
                             (t,0,1-t)
\]
through every angle. In particular $\mathcal P(p,0)=\{p\}$. These circles lie on the unit sphere. For $t>0$ the point opposite $p$ on the circle is at distance $B_* L(t)$ from $p$.

\begin{thm}\label{fiber}
Let $D$ be any closed subset of $[0,1]^2$ with complement effectively open relative to $K$. In the same field as Theorem~\ref{mainA}, one can choose an arc $E_i$ uniformly from this description such that, for every $x\in[0,1]$ with $p=E_i(x)$,
\begin{equation}\label{fullfiber}
           \mathcal C(p)=\{p\}\cup
                  \bigcup_{t:(x,t)\in D}\mathcal P(p,t).
\end{equation}
Distinct circles on the right with positive parameters have no common point other than $p$.
\end{thm}

\begin{proof}
Use the grid relation of Lemma~\ref{grid} with $O_i$ the complement of $D$ directly. The choice of the polynomial field used the universal enumeration, without requiring the closed set to be a hypograph. Let $y\in\mathcal C(p)$ with $y\ne p$. Use a sequence of starts tending to $p$ and endpoints tending to $y$. The estimates of Section~\ref{detune} force rounding to exact tuples, with $n\to\infty$. Passing to a subsequence gives $k_c/n\to t$, with $(x,t)\in D$. The normalized axes up to sign converge to the direction of $(t,0,1-t)$. We can use the axis $D_{\rm ax}/(rn)$ where $D_{\rm ax}$ denotes the vector in \eqref{Y}, reversing the angle if necessary. Along a further subsequence the angles converge modulo $2\pi$. All other blocks tend to their initial values at $p$, so $y\in\mathcal P(p,t)$ by continuity of rotation.

Conversely, take any $(x,t)\in D$ with $t>0$. The second assertion of Lemma~\ref{grid} gives accepted samples converging to it. In Section~\ref{attain} the angle lower bound tends to infinity. Thus any prescribed angle in $[0,2\pi]$ can replace the half turn in that argument. The same normalization, with the same choice of the small lifting coordinates after the base segment, yields every endpoint of $\mathcal P(p,t)$. The point $p$ itself is always realized, even at an empty section of $D$.

For the intersection statement, an endpoint $y$ on two circles must have output displacement orthogonal to both axes. For distinct parameters those axes span the first and third coordinate directions. The displacement has only a second coordinate, while the initial output vector points along the third axis. Preservation of its norm then forces the displacement to vanish.
\end{proof}

\begin{cor}\label{fiberread}
On the chosen arc, membership in an arbitrary such $D$ for positive second coordinate can be tested by membership of a single specified pair in the closed orbit relation. For rational $x,t>0$ the pair has rational coordinates.
\end{cor}

\begin{proof}
Use $p=E_i(x)$ and the point obtained by a half turn about $a=(t,0,1-t)$ in its output block. The map on that block is
\[
                  Y\longmapsto
                 2\frac{a\cdot Y}{a\cdot a}a-Y.
\]
This is rational in the parameters and has a nonzero displacement for $t>0$. Apply the intersection assertion of Theorem~\ref{fiber}. If desired one can include the boundary $t=0$ by first mapping the entire second coordinate interval affinely onto $[1/2,1]$ and using the resulting closed set.
\end{proof}

\begin{prop}\label{paircomplex}
In the fixed field of Theorem~\ref{mainA}, membership of a rational pair of unit points in $\overline{\mathcal R}$ is $\Pi^0_2$-complete. The first point can be required to be an equilibrium.
\end{prop}

\begin{proof}
For the upper bound, for every positive integer $k$ ask for some rational unit start within $2^{-k}$ of the first point and some rational nonnegative time at which its position is within $2^{-k}$ of the second. Strict tests are semidecidable as in Lemma~\ref{test}. Density and continuity make this equivalent to membership in the closure. This gives the stated universal-existential form.

For hardness take any predicate $\forall n\,\exists j\,R(e,n,j)$ with recursive matrix. Its failure is enumerable in $K$ since the oracle can decide whether a given $n$ admits any witness. Use an oracle program for $O_i$ that lists the whole square upon observing failure and otherwise lists nothing. This program index is obtained effectively from $e$ without using the oracle. Hence $D_i$ is the whole square on true instances and empty otherwise. Use Corollary~\ref{fiberread} at $x=t=1$.
\end{proof}

These descriptions persist under the quadratic embeddings with the interpretation of allowable starts from Theorem~\ref{mainC}. For the relative version the claim follows by a homeomorphism of compact spaces. For the ambient version Proposition~\ref{tracking} replaces any sequence of starts tending to the embedded equilibrium by a sequence on the graph, with endpoint errors tending uniformly to zero. The resulting endpoint set is the embedded fiber. The rational half-turn test can then be applied before the embedding. In particular the lower bound on pair complexity transfers, and the upper bound uses finite witnesses on the relevant compact space as above.

\section{Invariant families of Euler velocities}\label{sec:euler}

We state a dynamical consequence with a different phase space. On a compact Riemannian manifold without boundary consider the incompressible Euler equation
\[
        \partial_t U+\nabla_U U=-\nabla p,\qquad
        \Div U=0 .
\]
The question for the following application is stability within a prescribed finite-dimensional invariant family of smooth velocities. No assertion of stability to general fluid perturbations is made.

The embedding theorem of Tao~\cite[Theorem 1.1]{Tao} gives the following implication. If a finite-dimensional homogeneous quadratic field $Q(y)$ satisfies $y\cdot Q(y)=0$ identically, there is a compact Riemannian manifold and a linear injection $T$ of its coefficient space into smooth divergence-free velocities such that $T(y(t))$ solves the Euler equation whenever $\dot y=Q(y)$. Indeed the polarization of the quadratic field is a symmetric bilinear map and the Euclidean inner product supplies the positive definite cancellation form in that theorem. See also the sphere construction in Torres de Lizaur~\cite{Torres}.

\begin{cor}\label{eulerconcl}
There exists one compact Riemannian manifold and a finite-dimensional invariant linear family of smooth Euler velocities such that, in fixed linear coordinates on this family, relative Lyapunov stability at an input rational unit equilibrium is $\Pi^0_3$-complete. The existence test along a computable sequence of rationally parametrized equilibrium arcs is $\Sigma^1_1$-complete. There is also an application with perturbations restricted to a compact invariant submanifold on which all nonstationary solutions are periodic.
\end{cor}

\begin{proof}
For the first assertion use the ambient quadratic field of Section~\ref{ambient} with Tao's theorem. Its entire coefficient space maps onto the linear family. Norm conservation gives complete solutions. The injection gives a homeomorphism onto its image with any fixed norm on that finite-dimensional space. For instance, restricting the $L^2$ norm or a fixed $C^k$ norm of the velocities gives a norm equivalent to the coefficient norm. The same relative topology is induced by smooth convergence since convergence of coefficients implies convergence in each of these norms, and conversely $L^2$ convergence suffices. Thus stability for all nearby coefficient vectors is precisely stability relative to this linear family.

The input convention uses the fixed coordinates on the image, so the reductions and upper-bound tests are the ones already proved. For the second application use the quadratic field \eqref{liftrel}, and restrict to the image under $T$ of the compact invariant sphere \eqref{Irel}. There the orbit correspondence also preserves periodicity.
\end{proof}

Exact metric assertions in the fluid family require a specified norm. If we equip the linear family with $\|T(y)\|_*=\|y\|$, then the profiles, equality of distances and closed-relation assertions transfer literally. An arbitrary equivalent norm need not preserve equidistance or numerical escape values. The corollary for stability does not require any particular choice among equivalent norms. The finite-dimensional coordinates are part of the description of the queries. There is no reduction here from an input given solely by general manifold data.

\section{Scope of the results}

The periodic realization encodes an enumeration by selecting the heights and directions available to excursions from a shrinking neighborhood. Every individual moving initial point traverses just one periodic orbit. The distinction between this local family of orbits and an individual orbit also appears in Theorem~\ref{fiber}. At each prescribed equilibrium the individual orbit consists of a single point, while its fiber in the closed orbit relation can encode an arbitrary effectively closed section relative to $K$.

The two quadratic realizations leave a specific question. Can a single homogeneous quadratic field on Euclidean space preserve volume and norm, have all moving orbits periodic, and realize all admissible escape profiles for unrestricted ambient perturbations? The relative construction keeps volume by a skew action on independent tensor variables. The ambient construction makes their deviations contract, and its proof uses this contraction for every start in a neighborhood. A volume-preserving flow on a compact energy sphere cannot send a neighborhood of positive volume uniformly into arbitrarily thin tubes around a lower-dimensional graph. Any approach combining these properties must account for the transverse motion in another way.

\end{document}